\documentclass[12pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{taillemma}{Lemma}[section]
\newtheorem{corollary}[taillemma]{Corollary}
\newcommand{\dd}[1]{\lVert #1\rVert}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ph}{\varphi}
\title[The top of quadratic Lagrange spectra]%
{The top of quadratic Lagrange spectra\\ for periods $(1,v)$}
\author{}
\thanks{Tomislav Pejkovi\'c proposed the topic and guided the research
presented in this paper. Department of Mathematics, Faculty of Science,
University of Zagreb, Bijeni\v{c}ka cesta~30, 10000 Zagreb, Croatia
(\texttt{pejkovic@math.hr}).}
\subjclass[2020]{Primary 11J06, Secondary 11J70, 11J17}
\keywords{Quadratic Lagrange spectrum, Hurwitz constant, continued fractions,
quadratic irrationals, Diophantine approximation}
\date{}
\hypersetup{
 pdftitle={The top of quadratic Lagrange spectra for periods (1,v)},
 pdfauthor={},
 pdfsubject={Number Theory (math.NT)},
 pdfkeywords={Quadratic Lagrange spectrum, Hurwitz constant, continued fractions,
 quadratic irrationals, Diophantine approximation}
}
\begin{document}
{\footnotesize\fontencoding{OT1}\selectfont}
\begin{abstract}
Let $E$ consist of the real numbers whose continued fractions
eventually repeat a given block of positive integers, allowing cyclic
permutations and reversal. For each irrational $\xi\notin E$ we take
the lower limit of $2|\xi-\beta|/|\beta-\beta'|$ as $\beta$ ranges
over $E$ and the distance between $\beta$ and its conjugate $\beta'$
tends to zero. These constants form the quadratic Lagrange spectrum.

For every block $(1,v)$ we determine the largest constant and all
numbers at which it is attained. For $v=1,2,3$ there is no second
largest value. For $v=4$ the maximum is $1/8$ and the second largest
value is $1-5\sqrt2/8$. The latter is a limit point.
For $v\ge5$ the two largest values are isolated. They occur at the
golden ratio and at $1+\sqrt2$, with $1+\sqrt2$ giving the larger
value up to $v=32$ and the golden ratio from $v=33$ onwards.
Among the blocks $(1,v)$ with $v\ge2$, the formula proposed by
Bugeaud for the maximum fails precisely for $3\le v\le32$.

For an arbitrary block we prove that the constant of $\xi$ can be
obtained by appending one fixed tail to successively longer initial
segments of its continued fraction. The tail repeats the block from
a suitable starting point in one of the two directions, with a possible
change to the first digit alone. The necessary change can be arbitrarily
large. We also show that testing only quadratic irrationals of bounded
period length can give an arbitrarily small fraction of the Hurwitz
constant.
\end{abstract}
\maketitle

\noindent\textbf{Use of artificial intelligence.}
The research was carried out under human direction from the choice
of topic and research questions to the selection of results for the
paper. OpenAI's ChatGPT developed the constructions and proofs,
checked calculations and references, and drafted and revised the
manuscript. Anthropic's Claude reviewed an earlier version and
suggested, among other things, studying the full family $(1,v)$.
The proofs have not been independently reviewed by a human referee
or formally verified.

\section{Introduction}

To approximate $1+\sqrt2=[\overline 2]$ by quadratic irrationals
whose partial quotients eventually alternate between $1$ and $4$,
we can use the sequence
\[
 [2,\overline{1,4}],\quad [2,2,\overline{1,4}],\quad
 [2,2,2,\overline{1,4}],\quad\ldots\,.
\]
We shall see that this choice gives the best possible lower limit
of the normalized errors and that $1+\sqrt2$ is one of the hardest
numbers to approximate in this way.

Let $\alpha$ be a real quadratic irrational with conjugate $\alpha'$.
Following Pejkovi\'c~\cite{P}, we denote by $E_\alpha$ the set of
numbers whose ordinary real continued fractions have a common tail
with that of $\alpha$ or $\alpha'$. By Serret's theorem,
\[
 E_\alpha=\mathrm{PGL}_2(\Z)\{\alpha,\alpha'\}.
\]
Thus we allow integral fractional linear transformations of determinant
$\pm1$. Lin~\cite{L} uses $\mathrm{PSL}_2(\Z)$ in his definition.
Restricting the determinant to $1$ can give a smaller set.

For an irrational $\xi$ outside $E_\alpha$ we use the normalization
of Parkkonen and Paulin~\cite{PP} and put
\[
 c_\alpha(\xi)=\liminf_{\substack{\beta\in E_\alpha\\|\beta-\beta'|\to0}}
 \frac{2|\xi-\beta|}{|\beta-\beta'|}.
\]
Thus we measure the error $|\xi-\beta|$ relative to half the
distance between $\beta$ and its conjugate $\beta'$. The larger
$c_\alpha(\xi)$ is, the harder it is to approximate $\xi$ in this
sense.

The values $c_\alpha(\xi)$ form the quadratic Lagrange spectrum of
$\alpha$. Its supremum
\[
 K_\alpha=\sup_{\xi\in\R\setminus(\Q\cup E_\alpha)}c_\alpha(\xi)
\]
is the Hurwitz constant of $\alpha$.

For $m=1,2,\ldots$ put $\ph_m=[\overline m]=(m+\sqrt{m^2+4})/2$.
Bugeaud~\cite[\S3.8, (3.8)]{B} suggested that two extreme cases
should suffice to determine $K_\alpha$. In one case every partial
quotient is $1$, giving the golden ratio $\ph_1$. In the other they
are all equal to $m$ and we let $m$ tend to infinity. The proposed
formula, called a conjecture by Lin~\cite[Remark~1.3]{L}, is
\begin{equation}\label{prediction}
 K_\alpha=\max\{c_\alpha(\ph_1),L_\alpha\},\qquad
 L_\alpha=\lim_{m\to\infty}c_\alpha(\ph_m).
\end{equation}
We consider this formula for $\ph_1\notin E_\alpha$, so that the
first term is defined.

For $\alpha=[\overline{u,v}]$, Lin~\cite[Theorem~1.2 and Remark~1.3]{L}
proved~\eqref{prediction} for $v\ge u\ge9$ and announced an extension
to $v\ge u\ge4$. For these periods the map $x\mapsto u-x$ interchanges
$\alpha$ and $\alpha'$ and has determinant $-1$. Thus either convention
on the determinant gives the same union of orbits.

We consider the family $u=1$. The two comparison values are known
from Lin~\cite[Lemmas 4.1 and 4.2]{L} when $v\ge2$.
To find the maximum one must also consider other continued fractions.
For instance, precisely the expansions giving the largest value for
$(1,3)$ give the second largest value for $(1,4)$.

\begin{theorem}\label{top}
Let $v\ge1$ be an integer and $\alpha=[\overline{1,v}]$.

\smallskip\noindent\textup{(i)} For $v=1,2$ we have
\[
 K_\alpha=L_\alpha=\frac{v+2}{\sqrt{v(v+4)}}-1 .
\]
The maximum is attained precisely at the numbers whose continued
fractions have a tail
\[
 n_1,B_1,n_2,B_2,\ldots,\qquad n_i\to\infty,
\]
where each $B_i$ is empty or consists of a single $1$.
There is no second largest value.

\smallskip\noindent\textup{(ii)} For $v=3,4$ the value
\[
 C_v=1-\frac{v+1}{\sqrt{v(v+4)}}
     =\lim_{n\to\infty}c_\alpha([\overline{2,n}])
\]
is attained precisely at the numbers whose continued fractions have a tail
\[
 B_1,n_1,B_2,n_2,\ldots,\qquad B_i\in\{(2),(1,1)\},\qquad n_i\to\infty .
\]
For $v=3$ we have $K_\alpha=C_3$ and there is no second largest value.
For $v=4$ the maximum is $c_\alpha(\ph_2)=1/8$, attained precisely
on $E_{\ph_2}$. The second largest value is $C_4=1-5\sqrt2/8$ and
there is no third largest value.

\smallskip\noindent\textup{(iii)} For $v\ge5$ the two largest values
are as follows.
\[
 \begin{array}{c|cc}
     &\text{largest}&\text{second largest}\\ \hline
 5\le v\le32 & c_\alpha(\ph_2)&c_\alpha(\ph_1)\\
 v\ge33      & c_\alpha(\ph_1)&c_\alpha(\ph_2)
 \end{array}
\]
Both are isolated. For $i=1,2$ the value $c_\alpha(\ph_i)$ is
attained precisely on $E_{\ph_i}$.
\end{theorem}

For $v=1$ the value of the maximum and the fact that it is not
isolated are due to Bugeaud~\cite[Theorem~1.1 and \S3.6]{B} and
Parkkonen and Paulin~\cite[Proposition~1.4]{E}. The description
in part~(i) allows infinitely many isolated ones, even for the golden
ratio. For $v=1,2,3$ every maximizing continued fraction has unbounded
partial quotients.

It follows from Theorem~\ref{top} and the evaluations
in Section~\ref{sec:values} that among $v\ge2$ formula~\eqref{prediction}
fails precisely for $3\le v\le32$. For $v=4$ even the second largest
value exceeds both comparison values, since
\[
 C_4>c_\alpha(\ph_1)=\frac7{2\sqrt{10}}-1>
 L_\alpha=\frac3{2\sqrt2}-1 .
\]
For example, $[0,2,3,2,4,2,5,\ldots]$ attains $C_4$.
We may independently replace any of the $2$'s by two consecutive
$1$'s without changing the constant. No quadratic irrational attains
$C_4$, since its partial quotients are bounded. For $n\ge3$ the
values at $[\overline{2,n}]$ are therefore strictly below $C_4$
and tend to $C_4$.

Lin~\cite[Remark~1.4]{L} observed that the maximum is isolated
for $v\ge u\ge9$ and asked about the occurrence of a discrete sequence
at the top of the spectrum. For $(1,4)$ the maximum is isolated but
the second largest value is a limit point.
If we exclude $E_{\ph_2}$ and require the partial quotients to be
eventually at most $N$, the maximum is attained on $E_{\ph_1}$ for
$N\le56$ and on $E_{[\overline{2,N}]}$ for $N\ge57$
(Theorem~\ref{bounded}).

Over $\mathbb F_q((Y^{-1}))$, Bugeaud~\cite[end of \S5, p.~16 of the preprint]{B2}
disproved an analogous conjecture of Parkkonen and Paulin. In his example the degrees
of the partial quotients alternate between $1$ and $4$, and the maximum
is attained at $[0,\overline{A}]$ for $\deg A=2$.

\subsection*{A direct counterexample to Bugeaud's formula}
We can disprove~\eqref{prediction} without determining the maximum.
Put $P=[\overline{1,4}]$, $Q=[\overline{4,1}]$ and $r=\ph_m$.
For $\beta\in E_P$ define
\[
 F_m(\beta)=\frac{2|(r-\beta)(r'-\beta')|}{|r-r'|\,|\beta-\beta'|}.
\]
We claim that $c_P(r)=\inf_{\beta\in E_P} F_m(\beta)$.

The map $T(x)=m+1/x$ fixes $r$ and $r'$ and maps $E_P$ onto itself.
Using $T(x)-T(y)=(y-x)/(xy)$ and $rr'=-1$, we obtain
$F_m(T(\beta))=F_m(\beta)$. Since
\[
 \frac{T(x)-r}{T(x)-r'}=\frac{r'}r\,\frac{x-r}{x-r'}
 \qquad\text{and}\qquad |r'/r|<1,
\]
both $T^n(\beta)$ and $T^n(\beta')$ tend to $r$. Indeed, neither
starting point is $r'$, since $r'$ has least period length one
and every element of $E_P$ has least period length two.
Thus the conjugate distance tends to zero and the normalized errors
of $T^n(\beta)$ tend to $F_m(\beta)$,
so $c_P(r)\le F_m(\beta)$. Conversely, along any sequence realizing
the lower limit defining $c_P(r)$, we have $\beta,\beta'\to r$,
since the lower limit is finite and $|\beta-\beta'|\to0$.
Thus $|r'-\beta'|/|r-r'|\to1$, which proves the claim.

The primitive polynomial $4X^2-4X-1$ of $P$ has discriminant $32$.
Integral unimodular substitutions preserve primitivity and discriminant.
Hence the primitive polynomial of $\beta$ has the form $qX^2-2hX+a$,
where $h^2-qa=8$. We choose its sign so that $\beta=(h+\sqrt8)/q$.
Using $r+r'=m$ and $rr'=-1$ gives
\[
 F_m(\beta)=\left|1-\frac{q+mh-a}{\sqrt{8(m^2+4)}}\right|.
\]
For $m=1$ the integer $q+h-a$ is odd, since $h\equiv qa\pmod2$
and $q,a$ cannot both be even. The closest odd integer to $\sqrt{40}$
is $7$. For $m=2$ the integer $q+2h-a$ cannot be $8$, since then
$F_2(\beta)=0$ and $\ph_2$ would belong to $E_P$. Taking $\beta=P$
gives $7$ and $9$, respectively. Thus
\[
 c_P(\ph_1)=\frac7{2\sqrt{10}}-1<\frac18=c_P(\ph_2).
\]
For $m=2$ the iterates of $P$ are precisely the approximants at the
beginning of the paper. Finally, taking $\beta=Q+1=3+\sqrt8$ gives
$q+mh-a=3m$, whence
\[
 \limsup_{m\to\infty}c_P(\ph_m)\le\frac3{\sqrt8}-1<\frac18 .
\]
This proves that neither term in~\eqref{prediction} can account
for the value at $\ph_2$.

To determine the two largest values we need an estimate valid for
every $\xi$. We derive a continued fraction formula for $c_\alpha(\xi)$
in Section~\ref{sec:local} and use it in Section~\ref{sec:top} to
prove Theorem~\ref{top} for $v=4$. The separate formulas Bugeaud proposed for
$c_\alpha(\ph_1)$ and $L_\alpha$ immediately after (3.8) in~\cite{B}
are valid whenever the respective quantities are defined.
We prove them and complete the proof of Theorem~\ref{top}
in Section~\ref{sec:values}.

\subsection*{Approximants with a common tail}
Given $\xi=[a_0,a_1,\ldots]$, keep $a_0,\ldots,a_j$ and continue
with the period of $\alpha$. We may start anywhere in the period,
read it in either direction and add an integer $k$ to the first
appended digit, keeping that digit positive. Can we make these choices
independently of $j$ and still obtain $c_\alpha(\xi)$ as the lower
limit of the normalized errors?

In Section~\ref{sec:fixed} we answer this question, left open by
Pejkovi\'c~\cite[after (1)]{P}, affirmatively. We also give a sharp
condition for leaving the first digit unchanged
(Corollary~\ref{unchanged}). Restricting $k$ to $[-N,N]$
increases the best value by at most $3/(N+1)$ for $N\ge1$
(Theorem~\ref{fixed}).
For fixed $\alpha$ and $\xi$ this error is eventually zero. For
each fixed $\alpha$, however, the order $1/N$ is best possible
uniformly in $\xi$. In Section~\ref{sec:prescribe}
we show that, for each $\alpha$, every sufficiently large positive
integer $k$ is necessary for some quadratic $\xi$ of period length
at most five. For $\alpha=\ph_2$ a bound of four would fail
(Proposition~\ref{short}).

\subsection*{Quadratic irrationals of bounded period length}
Even though the constants at quadratic irrationals are dense in the
spectrum, none of them equals $L_\alpha$ (Corollary~\ref{field}).
Is there an integer $\ell$ such that, for every $\alpha$, we can recover
$K_\alpha$ by taking the supremum of $c_\alpha(\xi)$ over quadratic
irrationals $\xi\notin E_\alpha$ of least period length at most $\ell$?
In Section~\ref{sec:tests} we show that for any fixed $\ell$ this
supremum can be an arbitrarily small fraction of $K_\alpha$.
We characterize the families of quadratic irrationals for which this
can happen while $K_\alpha$ stays bounded away from zero
(Theorem~\ref{families}).

\section{A continued fraction formula}\label{sec:local}

Let $\xi=[a_0,a_1,\ldots]\notin\Q\cup E_\alpha$. We first compute the
error made when we keep $a_0,\ldots,a_j$ and replace the rest of the
continued fraction by a quadratic irrational $z>1$ in $E_\alpha$.
Writing $p_j/q_j=[a_0,\ldots,a_j]$ for the $j$th convergent of
$\xi$, we obtain
\[
 M_j(z)=[a_0,\ldots,a_j,z]
       =\frac{p_jz+p_{j-1}}{q_jz+q_{j-1}}.
\]
We call the position just before $a_{j+1}$ the $j$th cut. For $j\ge1$
write
\[
 x_j=[a_{j+1},a_{j+2},\ldots],\qquad
 y_j=[0,a_j,a_{j-1},\ldots,a_1]=q_{j-1}/q_j.
\]
Thus $\xi=M_j(x_j)$. Since $M_j$ has determinant $\pm1$, subtraction
gives, for $\beta=M_j(z)$,
\begin{equation}\label{error}
 \frac{2|\xi-\beta|}{|\beta-\beta'|}
 =\frac{2|(x_j-z)(y_j+z')|}{(x_j+y_j)|z-z'|}
 =:R(x_j,y_j;z).
\end{equation}
This is Bugeaud's formula~\cite[(3.4)]{B}, with $x_j=D_j$
and $y_j=1/d_j$ in his notation. For $z=\rho+k$ it is also
formula~(4) of Pejkovi\'c~\cite{P}.
We use the same expression $R(x,y;z)$ for $x\ge1$, $0\le y\le1$ and
any $z\in E_\alpha$. Identity~\eqref{error} still holds for $z<1$ if
we interpret $M_j(z)$ by the fractional linear formula.

\subsection*{The choice of the tail}
Let $T_\alpha$ be the set of reduced elements of $E_\alpha$, that is,
those $\rho$ for which $\rho>1$ and $-1<\rho'<0$. By the theorems of
Galois and Serret, the elements of $T_\alpha$ are obtained by repeating
the period of $\alpha$, starting at any position and reading in either
direction. Indeed, if $\rho=[\overline{b_1,\ldots,b_s}]$, then
$-1/\rho'=[\overline{b_s,\ldots,b_1}]$.

We shall use tails of the form $\rho+k$, where $\rho\in T_\alpha$
and $k$ is an integer. Adding $k$ changes only the first partial
quotient of $\rho$. For example,
\[
 [\overline{4,1}]+2=[6,1,4,1,4,\ldots]=[6,\overline{1,4}].
\]
Such a tail can be appended to $a_0,\ldots,a_j$ in an ordinary real
continued fraction precisely when $\lfloor\rho\rfloor+k\ge1$.
For the moment we allow all integers $k$ and put
\[
 H(x,y)=\min_{\rho\in T_\alpha,\ k\in\Z}R(x,y;\rho+k).
\]

An arbitrary approximant may have many digits between the prefix
it shares with $\xi$ and the start of its period.
Theorem~\ref{local} reduces the computation of $c_\alpha(\xi)$ to
finitely many choices at each cut. Write
\[
 m=a_{j+1},\qquad u=[0,a_{j+2},a_{j+3},\ldots],\qquad
 v=[0,a_j,a_{j-1},\ldots,a_1].
\]
Then $(x_j,y_j)=(m+u,v)$. We can also interchange the two fractions
on the two sides of $m$, keeping $m$ in place. This gives
the pair $(m+v,u)$.

\begin{theorem}\label{local}
For every $\xi\notin\Q\cup E_\alpha$ we have
\[
 c_\alpha(\xi)=\liminf_{j\to\infty}H(x_j,y_j).
\]
For any integer $m\ge1$ and $0\le u,v\le1$, $H(m+u,v)$ is the
minimum of $R(x,y;\rho+k)$ over $\rho\in T_\alpha$, $k\in\{-1,0,1\}$
and $(x,y)\in\{(m+u,v),(m+v,u)\}$.
\end{theorem}

\begin{proof}
\emph{The finite minimum.}
For fixed $\rho$ the numerator of $R(m+u,v;\rho+k)$ is twice
the absolute value of a quadratic in $k$ with roots
$m+u-\rho$ and $-v-\rho'$. Between the roots this absolute value
is strictly concave, and outside them it increases with the distance
from the nearer root. Every minimizing integer must therefore be
the floor or ceiling of one of the roots.

Since $-1<-v-\rho'<1$, the second root gives only $0,\pm1$.
To treat the first root put
\[
 b=\lfloor\rho\rfloor,\qquad \tau=b-\rho',\qquad k^*=m-b-k.
\]
Then $\tau\in T_\alpha$ since $\tau>1$ and $-1<b-\rho<0$.
Moreover,
\[
 m+v-\tau-k^*=v+\rho'+k,\qquad u+\tau'+k^*=m+u-\rho-k.
\]
Thus the two factors in the numerator exchange places and
$\tau-\tau'=\rho-\rho'$. We obtain the identity
\begin{equation}\label{reverse}
 R(m+u,v;\rho+k)=R(m+v,u;\tau+k^*).
\end{equation}
The substitution is an involution. If $k$ is the floor or ceiling
of $m+u-\rho$, then $k^*$ is the ceiling or floor of $-u-\tau'$.
This proves the finite formula. In the original order every minimizing
$k$ belongs to
\[
 \{0,1,-1,m-b,m-b+1,m-b-1\}.
\]
In particular $z=\rho+k\ge\rho-b>0$.

\emph{The upper bound.}
At each cut choose $z=\rho+k$ giving $H(x_j,y_j)$ and put $\beta=M_j(z)$.
Since $T_\alpha$ is finite, the preceding lower bound for $z$ is
uniform in $j$. It follows that
\[
 |\beta-\xi|=\frac{|x_j-z|}{q_j^2(x_j+y_j)(z+y_j)}
 \le\frac{1/x_j+1/z}{q_j^2}\longrightarrow0.
\]
To use the definition of $c_\alpha(\xi)$ we also need
$|\beta-\beta'|\to0$.
Let $A_\beta$ be the positive leading coefficient of the
primitive minimal polynomial of $\beta$ and let $\mathfrak d_\alpha$
be the discriminant of the primitive minimal polynomial of $\alpha$.
Since unimodular substitutions preserve the discriminant and primitivity,
\[
 A_\beta|\beta-\beta'|=\sqrt{\mathfrak d_\alpha}.
\]
Thus $|\beta-\beta'|$ is bounded above. If it were bounded away from
zero on a subsequence, $A_\beta$ and both roots would be bounded there.
All coefficients would then be bounded, leaving only finitely many
possibilities for $\beta$, contrary to $\beta\to\xi\notin E_\alpha$.
By~\eqref{error} this proves $c_\alpha(\xi)\le\liminf_j H(x_j,y_j)$.

\emph{The converse.}
Take a sequence of approximants $\beta$ realizing the lower limit
in the definition of $c_\alpha(\xi)$.
The upper bound is finite since $R(x_j,y_j;\rho)$ is bounded for
any fixed $\rho\in T_\alpha$. Thus $\beta,\beta'\to\xi$.
For each sufficiently late term we shall find a cut $j$, with $j\to\infty$,
at which
\[
 \frac{2|\xi-\beta|}{|\beta-\beta'|}
 \ge\min\{H(x_j,y_j),H(x_{j+1},y_{j+1})\}.
\]

To find the cut, start with $\xi,\beta,\beta'$ and apply
$w\mapsto1/(w-n)$ to all three numbers as long as the last two
exceed the current integer part $n$ of the first.
Two successive steps force $0<w-n<1$ for each of the last two numbers.
Indeed, $1/(w-n)$ must exceed the next digit, which is at least one.
Continuing indefinitely would give them the expansion of $\xi$.
On the other hand, the number of steps tends to infinity as
$\beta,\beta'\to\xi$, since any fixed initial segment of the
continued fraction of $\xi$ is shared by all sufficiently close numbers.
If we have removed $a_0,\ldots,a_j$ when the procedure stops, write $x=x_j$, $y=y_j$, $m=\lfloor x\rfloor$,
$z=M_j^{-1}(\beta)$. Both $z,z'$ are positive and at least one is below $m$.
Our aim is to replace $z$ by an integer translate of a reduced
element without increasing $R(x,y;z)$. A sufficient condition for
$z$ itself to be such a translate is $z-\lceil z'\rceil>1$.
Indeed, the conjugate of $z-\lceil z'\rceil$ lies in $(-1,0)$.

We first separate the conjugates by an integer $h$ between $0$
and $m$, using mediants if they lie in the same unit interval.
A reflection, if needed, puts $z$ on the right of $h$. If both
conjugates are still within one unit of $h$, we invert at $h$
when $h<m$ and pass to the next cut when $h=m$.

\emph{Separating the conjugates.}
Suppose that $z,z'$ lie in the same interval $(h,h+1)$ with
$h\in\Z$, $0\le h<m$. We first move them to opposite sides of
$h$. Put $X=x-h>1$, $Y=y+h>0$. Choose
\[
 0\le a/b<c/d\le1,\qquad bc-ad=1,
\]
so that $z-h,z'-h$ lie between these fractions and on opposite sides
of their mediant $(a+c)/(b+d)$. Starting with $0/1,1/1$, insert mediants until the
two points separate. This terminates since the lengths $1/(bd)$ tend
to zero if the process continues. Write
\[
 z-h=\frac{ct+a}{dt+b},\qquad z'-h=\frac{cs+a}{ds+b}.
\]
Then $t,s>0$ lie on opposite sides of $1$. Replace $z$ by $h+t/(t-1)$,
an integral unimodular transformation of $z$. After cancellation the
common denominator of the two ratios is $(x+y)|t-s|$. The factors
in the numerator apart from $2$ decrease, since
\[
 \begin{aligned}
 |(X-1)t-X|&<(dX-c)t+(bX-a),\\
 |(Y+1)s-Y|&<(dY+c)s+(bY+a).
 \end{aligned}
\]
Indeed, $a\le b-1$ and $1\le c\le d$ give $dX-c\ge X-1$,
$bX-a\ge X$, $dY+c\ge Y+1$ and $bY+a\ge Y$. The strict inequalities
for the two factors follow from $|p-q|<p+q$ for $p,q>0$.
Since $t$ and $s$ are on opposite sides of $1$, the new points
are on opposite sides of $h$, one at distance greater than $1$.

We continue to denote the two points by $z,z'$.
We now have an integer $h$ separating them. If they were
originally in different unit intervals, take any such $1\le h\le m$.
Reflecting both in $h$ if necessary gives $z>h>z'$ without increasing
the ratio, since $x>h>-y$. Indeed, if $z=h-a$ and $z'=h+b$ with $a,b>0$,
reflection replaces $(x-h+a)(y+h+b)$ by $|x-h-a|\,|y+h-b|$ and
preserves $|z-z'|$. If either distance from $h$ exceeds $1$,
then $z-\lceil z'\rceil>1$, so $z-\lceil z'\rceil\in T_\alpha$.

\emph{Both points within distance one of $h$.}
If $h=0$, the preceding mediant step has already put one point at
distance greater than one from $h$. Thus in the remaining case $h\ge1$
and $z=h+1/U$, $z'=h-1/V$ with $U,V>1$.
If $h<m$, put $A=x-h>1$ and $B=y+h>1$. Replacing $z$ by $h+U$
decreases the ratio, since over the common denominator $(x+y)(U+V)$
the numerator changes from $2(AU-1)(BV-1)$ to $2|A-U||B-V|$,
and $(AU-1)^2-(A-U)^2=(A^2-1)(U^2-1)>0$, with the same inequality
for $B,V$. Now both distances exceed $1$.
If $h=m$, recall that $z,z'$ now denote the pair after any
reflection in $m$. The preceding changes have not increased the ratio.
The identity $M_j(m+1/U)=M_{j+1}(U)$ preserves this last ratio
exactly. At the next cut it is $R(x_{j+1},y_{j+1};U)$, and
$U+\lfloor V\rfloor$ is reduced since $U'=-V$.
Thus in every case we obtain the claimed comparison at the current
or the next cut. Taking lower limits proves the result.
\end{proof}

By Theorem~\ref{local}, $H$ is a finite minimum of continuous functions
on each closed strip $m\le x\le m+1$. The formulas agree on the common
boundary of adjacent strips since both give $H$.

\subsection*{When \texorpdfstring{$\xi$}{xi} is quadratic}
Suppose $\xi$ is a real quadratic irrational outside $E_\alpha$.
Fix a position in the period of $\xi$ and let $j$ tend to infinity
through the cuts at that position. Then $x_j$ is a fixed purely
periodic number $r$ and $y_j\to-r'$. Indeed the number of
digits of the reversed period at the start of $y_j$ tends to infinity.
As the position varies, $r$ runs through the cyclic permutations of the
period of $\xi$ read forwards. By continuity, $c_\alpha(\xi)$ is the
least of the corresponding values $H(r,-r')$.

Interchanging $u,v$ replaces $r$ by $\lfloor r\rfloor-r'$. For
$r=[\overline{b_1,\ldots,b_s}]$ we have
$\lfloor r\rfloor-r'=[\overline{b_1,b_s,\ldots,b_2}]$ if $s\ge2$,
and $\lfloor r\rfloor-r'=r$ if $s=1$. This gives the rotations of the
reversed period. Thus
\begin{equation}\label{finite}
 c_\alpha(\xi)=c_\xi(\alpha)=
 \min_{\substack{r\in T_\xi,\ \rho\in T_\alpha\\k\in\{-1,0,1\}}}
 \frac{2|(r-\rho-k)(r'-\rho'-k)|}{(r-r')(\rho-\rho')}.
\end{equation}
Exchanging the representatives and negating $k$ gives the symmetry,
as in the observation about (6) in~\cite[\S2]{P}.

The product in~\eqref{finite} also occurs in the relative height
of Parkkonen and Paulin~\cite[(4.10)--(4.11)]{cross}. Indeed, for
$z\in E_\alpha$ the smaller of $R(r,-r';z)$ and $R(r,-r';z')$
is $2h_r(z)/(r-r')$ in their notation. Formula~\eqref{finite}
reduces the computation to two finite sets of reduced representatives
and the three integers $-1,0,1$.

\section{The two largest values for the period \texorpdfstring{$(1,4)$}{(1,4)}}\label{sec:top}

Put $P=[\overline{1,4}]$ and $Q=[\overline{4,1}]=4P$, so
$T_P=\{P,Q\}$.
Write $C=C_4$. We prove Theorem~\ref{top} for $v=4$ together with
a refinement. Since the
second largest value requires unbounded partial quotients, we ask
what replaces it when all sufficiently late digits are at most $N$.

\begin{theorem}\label{bounded}
Let $N$ be a positive integer. Among all
$\xi\notin\Q\cup E_P\cup E_{\ph_2}$ with partial quotients eventually
at most $N$, the maximum of $c_P(\xi)$ is
\[
 \begin{cases}
  \displaystyle\frac7{2\sqrt{10}}-1 & (1\le N\le56),\\[5pt]
  \displaystyle 1-\frac{5N+8}{\sqrt{32N(N+2)}} &(N\ge57).
 \end{cases}
\]
It is attained precisely on $E_{\ph_1}$ in the first case and on
$E_{[\overline{2,N}]}$ in the second.
\end{theorem}

In both proofs we first find the possible tails of $\xi$ under the
single assumption $c_P(\xi)\ge c_P(\ph_1)$. This is where the
threshold $57$ arises.

\subsection*{The error at a given cut}
We computed $c_P(\ph_1)$ and $c_P(\ph_2)$ in the introduction.
For general $\xi$ we use the same representation of the approximants.
For $z=P+k$ take $(q,h)=(4,2+4k)$ and for $z=Q+k$ take
$(q,h)=(1,2+k)$. Then $z=(h+\sqrt8)/q$ and
\[
 R(x,y;z)=\left|1-\frac{S_z}{\sqrt8}\right|,\qquad
 S_z=\frac{qxy+h(x-y)+(8-h^2)/q}{x+y}.
\]
If $m\to\infty$ and $u,v\to s$, the finite choices of
Theorem~\ref{local} give
\[
 H(m+u,v)\longrightarrow
 g(s)=\min_{\rho=P,Q}\frac{2\operatorname{dist}(s+\rho',\Z)}{\rho-\rho'}.
\]
Indeed, for fixed $\rho$ and $k$ the factor $|m+u-\rho-k|/(m+u+v)$
tends to one in either order of $u,v$. Both $g(0)=3/(2\sqrt2)-1$
and $g(1/2)=C$ are attained at $Q$. The former gives the limit for
$\ph_m$, since $\ph_m-m=-\ph_m'=1/\ph_m$.

\subsection*{The form of the continued fraction}
In both proofs the key to determining when equality holds is the
lower bound~\eqref{diagonal} for each sufficiently late block.

\begin{taillemma}[Structure of the tail]\label{structure}
Suppose $\xi\notin\Q\cup E_P\cup E_{\ph_1}\cup E_{\ph_2}$ and
$c_P(\xi)\ge c_P(\ph_1)$. Then the continued fraction of $\xi$ has a tail
\[
 B_1,n_1,B_2,n_2,\ldots,\qquad
 B_i\in\{(2),(1,1)\},\qquad n_i\ge57.
\]
\end{taillemma}

\begin{proof}
A single choice of $z$ with a small value of $R$ bounds $H$ from
above. We use this to rule out recurring patterns of digits. Put
\[
 D=\sqrt8\,(1-c_P(\xi)),\qquad
 D_*=\sqrt8\,(1-c_P(\ph_1))=2\sqrt8-\frac7{\sqrt5}.
\]
Then $D\le D_*<2.527$. At any cut we may evaluate $S_z$ at
$(x,y)=(x_j,y_j)$ or with the two sides of the digit interchanged.
In either case $H(x_j,y_j)\le |1-S_z/\sqrt8|$, and
\[
 |1-S_z/\sqrt8|<c_P(\xi)
 \quad\Longleftrightarrow\quad D<S_z<2\sqrt8-D.
\]
Since $2\sqrt8-D\ge 7/\sqrt5>25/8$, any fixed closed interval
contained in $(D,25/8]$ can contain such values of $S_z$ at only
finitely many cuts. Otherwise $H(x_j,y_j)$ would be at most
$c_P(\xi)-\delta$ along a subsequence for some fixed $\delta>0$,
contrary to Theorem~\ref{local}. In what follows we exclude a pattern
by finding one such interval for all its occurrences.

Here and below $x=x_j$ and $y=y_j$ unless we explicitly interchange
the two sides. Since $\xi$ lies outside $E_{\ph_1}$ and $E_{\ph_2}$, all runs of
ones and all runs of twos are finite.

\medskip\noindent\emph{Runs of ones.}
At the last $1$ in a run we have $1<x<3/2$. Evaluating at the
corners of the rectangle $1\le x\le3/2$, $0\le y\le3/4$ gives
$18/7\le S_P\le28/9$, which is excluded at all sufficiently late
cuts. Here and below the corner estimates follow from the fact
that the functions are fractional linear in each variable separately.

Thus $y>3/4$, so the preceding digit is $1$. Write
$x=1+s$, $y=1/(1+t)$, where $0<s\le1/2$ and $0<t<1/3$.
The digit before these two ones is at least $3$. Moreover,
\[
 3\ge S_Q=2+\frac{1+s+4t}{2+s+t+st}
          \ge 2+\frac{1+s}{2+s}.
\]
If $s\ge1/3$ the last expression is at least $18/7$. Hence all
sufficiently late runs of ones have length two and are flanked
by digits at least $3$.

\medskip\noindent\emph{Runs of twos.}
For a central digit $2$ the two fractions on its right and left
are $x-2$ and $y$. We shall use only $P$ and $Q+1$,
allowing either order of the two fractions. Put
\[
 F(s,t)=2+\frac{1+4(1+s)t}{2+s+t},\qquad
 G(s,t)=3+\frac{(s-4)t-1}{2+s+t}.
\]
Direct substitution gives, for $s\ge-1$ and $0\le t\le1$,
\begin{equation}\label{pairs}
 S_P(2+s,t)=F(s,t),\qquad S_{Q+1}(2+s,t)=G(s,t).
\end{equation}
At a $2$ we may take $(s,t)=(x-2,y)$ or $(y,x-2)$.
For $0\le s\le4/3$, $0\le t\le1/3$, the function $F$ increases in
$t$ and $G$ decreases in $t$. They agree at $t=s/(7+3s)$.
For fixed $s$ the maximum of the two functions is least there. Thus
\[
 \frac{103}{33}\ge\max\{F(s,t),G(s,t)\}\ge
 W(s)=\frac52+\frac{5s^2}{2(14+14s+3s^2)}.
\]
The upper bound follows from $G\le3$ and
$F(s,t)\le F(s,1/3)\le F(4/3,1/3)$.
The function $W$ increases for $s\ge0$. Thus if $W(s)$ exceeds
$D$ by a fixed positive amount, at least one of the two values
lies in an excluded interval, since $103/33<25/8$.

Consider a sufficiently late run of at least two twos. At either
end write $s$ for the fraction read outwards and $t$ for the
fraction read inwards. For example, at the first $2$ in
$\ldots,a,2,2,\ldots$ we have $s=[0,a,\ldots]$ reading left and
$t=[0,2,\ldots]$ reading right. The preceding argument about ones
gives $a\ge3$. At either end we first read inwards, taking
$(x,y)=(2+t,s)$. Thus $S_P=F(t,s)$ and $S_{Q+1}=G(t,s)$,
with $s\le1/3$ and $2/5\le t\le1/2$. If $s\ge1/16$, the corners give
$104/41\le F(t,s)\le52/17$, which is excluded. Thus both exterior
fractions are less than $1/16$.

For length two, writing $s'$ for the other exterior fraction, we get
$t=1/(2+s')\ge16/33$, so
$\max\{F(t,s),G(t,s)\}\ge W(16/33)>2.527$.
For length at least three we use the other order $(x,y)=(2+s,t)$,
so $S_P=F(s,t)$. Now $t$ starts with $[0,2,2,\ldots]$, so
$2/5\le t\le5/12$ since the next digit is at least $2$.
The corners now give $37/12\le F(s,t)\le53/17$. Both cases are
excluded by~\eqref{pairs}. Thus all sufficiently late twos are isolated.

\medskip\noindent\emph{A common estimate for the blocks $(2)$ and $(1,1)$.}
For either block let $p\le q$ be the two fractions obtained by
reading outwards from its ends, each starting with zero.
Both are at most $1/3$. If the neighbouring digits are $a$ and $b$, the first digit
after the zero in $q$ is $\min\{a,b\}$.
To bound this digit from below we shall bound $q$ from above.

For either block one of the values of $S_z$ is
\begin{equation}\label{block}
 F(s,q),\qquad s=
 \begin{cases}
 p &\text{for }(2),\\
 -p/(1+p) &\text{for }(1,1).
 \end{cases}
\end{equation}
For $(2)$ this follows from~\eqref{pairs}. For $(1,1)$ take the
$1$ adjacent to the fraction $q$ and read towards the other $1$,
interchanging the two sides if necessary. Then
$(x,y)=(1+1/(1+p),q)$ and $S_P=F(-p/(1+p),q)$.

For fixed $q$ the function $F(s,q)$ is fractional linear in $s$,
so its extreme values on $-q/(1+q)\le s\le q$ occur at the endpoints. Both endpoint functions
\[
 F(-q/(1+q),q)=2+\frac{1+5q}{2+2q+q^2},\qquad
 F(q,q)=2(1+q)+\frac1{2+2q}
\]
increase on $[0,1/3]$ and are at most $73/24<25/8$. The identity
\[
 F(s,q)=2+4q+\frac{1-4q(1+q)}{2+s+q}
\]
shows that $F$ decreases in $s$ for $q\le1/57$. In particular the
smaller endpoint value at $q=1/57$ is
\[
 F(1/57,1/57)=\frac{16705}{6612}>2.5264>D_*.
\]
Since both endpoint functions increase, every block with $q\ge1/57$
gives a value in $[16705/6612,73/24]\subset(D,25/8]$. Hence $q<1/57$
eventually. Since a fraction $[0,n,\ldots]$ with $n\le56$ is
at least $1/57$, both neighbours of every sufficiently late block
are at least $57$. We retain the estimate
\begin{equation}\label{diagonal}
 F(s,q)\ge F(q,q)\ge5/2.
\end{equation}

\medskip\noindent\emph{Larger digits.}
It remains to show that consecutive blocks are separated by just
one digit. At any sufficiently late $3$ both neighbours are at least $3$,
so $1\le x-2\le4/3$ and $y\le1/3$. Applying both identities
in~\eqref{pairs} gives
\[
 D_*< W(1)\le\max\{S_P,S_{Q+1}\}\le103/33<25/8.
\]
This excludes all sufficiently late occurrences of $3$.

For two adjacent digits at least $4$ take $r=1/x$ at the second.
We have $r,y\le1/4$. The preceding digit is either at least $8$,
giving $y\le1/8$, or at most $7$, giving $y\ge2/15$ since its
own predecessor cannot be a $1$. The corners give
\[
 \begin{aligned}
 \frac{89}{33}\le S_{Q+1}
 &=3+\frac{(1-6r)y-r}{1+ry}\le\frac{25}{8}
 &&(0\le y\le1/8),\\
 \frac{38}{15}\le S_P
 &=2+\frac{r+4(1-r)y}{1+ry}\le3
 &&(2/15\le y\le1/4).
 \end{aligned}
\]
Both intervals are excluded. This proves that the tail alternates
between blocks $(2)$ or $(1,1)$ and single digits at least $57$.
\end{proof}

By~\eqref{finite}, $c_P$ is constant on each of the sets
$E_{\ph_1}$ and $E_{\ph_2}$. We use this in both proofs below.

\begin{proof}[Proof of Theorem~\ref{top}\,\textup{(ii)} for $v=4$]
We already know that $c_P(\ph_2)=1/8$. Suppose now that $\xi\notin\Q\cup E_P\cup E_{\ph_2}$ and
$c_P(\xi)\ge C$. Since $C>c_P(\ph_1)$, we have
$\xi\notin E_{\ph_1}$. Thus Lemma~\ref{structure} applies and
$D=\sqrt8(1-c_P(\xi))\le5/2$. In the notation of~\eqref{block}, if
$q\ge\delta>0$ at infinitely many blocks, then~\eqref{diagonal} gives
\[
  D\le5/2<F(\delta,\delta)\le F(s,q)\le73/24
\]
at all sufficiently late such blocks. The interval $[F(\delta,\delta),73/24]$ is excluded by the
argument at the start of the proof of Lemma~\ref{structure}. Hence $q\to0$, which means that the separating digits
$n_i$ tend to infinity.

Conversely, consider a tail of the stated form. At $n_i$ we have
$x-n_i,y\to1/2$ since $[0,2]=[0,1,1]=1/2$. Hence
$H(x,y)\to g(1/2)=C$. At a single $2$ the pair $(x,y)$ tends to
$(2,0)$. At the first and second $1$ in a block it tends to $(2,0)$
and $(1,1)$, respectively. Their minima agree since
$R(1,1;z)=R(2,0;z+1)$. At $(2,0)$ the numerator of $S_z$ is
\[
 5+4k-4k^2\quad(z=P+k),\qquad
 9-(k+1)^2\quad(z=Q+k).
\]
Neither can be $6$, so the nearest possible integer to $2\sqrt8$
is $5$, attained at $P$. The minimum is therefore $C$. Passage to
these limits is legitimate since for bounded $m$ only finitely many
integers $k$ need be considered. We have thus shown that the only
value at least $C$ outside $E_{\ph_2}$ is $C$ itself, with the
stated set of equality cases.

For each fixed $n\ge3$, formula~\eqref{finite} gives
$c_P([\overline{2,n}])$ as the smaller of the two minima at the
digits $2$ and $n$. As $n\to\infty$, the fractions on either side
of $2$ tend to $0$, and those on either side of $n$ tend to $1/2$.
Thus the two minima tend to $H(2,0)$ and $g(1/2)$, respectively.
Both are equal to $C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bounded}]
For $N\le56$ Lemma~\ref{structure} leaves only $E_{\ph_1}$
at or above $c_P(\ph_1)$ after $E_{\ph_2}$ is excluded.
Suppose $N\ge57$ and put
\[
 a_N=\sqrt{1+2/N}-1,\qquad
 D_N=F(a_N,a_N)=\frac{5N+8}{2\sqrt{N(N+2)}}.
\]
To see why $a_N$ occurs, consider $[\overline{2,N}]$ at a digit $2$.
In the limit the fractions on both sides are $[0,\overline{N,2}]$. Their common
value is the positive solution of $a=1/(N+1/(2+a))$, namely $a_N$.

At either position $m=2,N$ of the period we have $x-y=m$,
$xy=m^2/(2N)$ and $x+y=m\sqrt{1+2/N}$ in the limit. Thus
\[
 2\sqrt{N(N+2)}\,S_z=qm+2Nh+\frac{2N(8-h^2)}{qm}.
\]
The two limiting fractions on either side of $m$ agree.
By Theorem~\ref{local} it therefore suffices to compute the
following six entries in each row.
\[
 \begin{array}{c|rrrrrr}
 m & P-1&P&P+1&Q-1&Q&Q+1\\ \hline
 2&8-3N&5N+8&5N+8&2+9N&2+8N&2+5N\\
 N&2&8N+2&16N-14&14+3N&5N+8&7N-2
 \end{array}
\]
There is no entry strictly between $5N+8$ and $7N-2$. Since
$5N+8<\sqrt{32N(N+2)}<6N+3$ and $6N+3$ is the midpoint of the two
entries, the nearest entry is $5N+8$.
Thus $c_P([\overline{2,N}])=1-D_N/\sqrt8$. This exceeds $c_P(\ph_1)$,
since $D_N$ decreases with $N$ and direct squaring gives
$D_{57}<2.5263<D_*$.

It remains to show that equality is possible only for the stated
period and that no larger value occurs. Let $\xi$ satisfy the
hypotheses of Theorem~\ref{bounded} and suppose
$c_P(\xi)\ge1-D_N/\sqrt8$. Then $D=\sqrt8(1-c_P(\xi))\le D_N$.
Since $1-D_N/\sqrt8>c_P(\ph_1)$ we have $\xi\notin E_{\ph_1}$.
By Lemma~\ref{structure} the blocks are eventually separated by
digits between $57$ and $N$. We use~\eqref{block} again.
At a sufficiently late block $(1,1)$ we have $s<0$ and $q\ge1/(N+1)$, whence
\[
 F(s,q)\ge F(0,q)\ge\frac52+\frac7{4N+6}
 >\frac52+\frac3{2N}>D_N.
\]
The last comparison follows by squaring, the difference of the
squares being $(5N+18)/(4N^2(N+2))$. Thus only finitely many such
blocks occur. At a sufficiently late block $(2)$ with a neighbouring digit at most
$N-1$ we have $q\ge1/N>a_N$. Consequently
\[
 F(s,q)\ge F(1/N,1/N)>F(a_N,a_N)=D_N .
\]
This too can happen only finitely often. The tail must therefore
alternate between $2$ and $N$, as claimed.
\end{proof}

\section{The comparison values and the periods \texorpdfstring{$(1,v)$}{(1,v)}}\label{sec:values}

For a general $\alpha$ we can still evaluate the two quantities in
Bugeaud's proposed formula for $K_\alpha$. We prove the expressions
given immediately after (3.8) in~\cite[\S3.8]{B}, with our convention
on equivalence. In Section~\ref{sec:prescribe} we shall see that if the integer
$k$ in a fixed tail $\rho+k$ must be large, then $c_\alpha(\xi)$
is close to $L_\alpha$.

Let $U$ be the set of purely periodic continued fractions obtained
by reading the period of $\alpha$ forwards from each possible
starting point.
Then $T_\alpha=U\cup\{-1/\tau':\tau\in U\}$. Write
$\Delta_\rho=\rho-\rho'$ and $\phi=\ph_1$.

For all sufficiently large $m$ we have $\ph_m\notin E_\alpha$.
Since $T_{\ph_m}=\{\ph_m\}$, $\ph_m\to\infty$ and $\ph_m'\to0$,
taking the limit in the finite minimum in~\eqref{finite} gives
\[
 \begin{aligned}
 L_\alpha=\lim_{m\to\infty} c_\alpha(\ph_m)
 &=\min_{\rho\in T_\alpha}\frac{2\operatorname{dist}(\rho',\Z)}{\Delta_\rho}\\
 &=\min_{\tau\in U}
 \frac{2\min\{-\tau',1+\tau',-\tau'(\tau-1)\}}{\Delta_\tau}.
 \end{aligned}
\]
Indeed, for $\rho=-1/\tau'$ we have $\rho'=-1/\tau$ and
$\Delta_\rho=\Delta_\tau/(-\tau\tau')$. This orientation contributes
$2\min\{-\tau',-\tau'(\tau-1)\}/\Delta_\tau$.

In fact, if $\xi\notin\Q\cup E_\alpha$ and all sufficiently late
digits of $\xi$ are at least $M$, then
\[
 c_\alpha(\xi)=L_\alpha+O(1/M)
\]
with an absolute implied constant. Indeed, at each sufficiently late
cut $m\ge M$ and $u,v\le1/M$. In either order $(p,q)$ of $u,v$, put
$B=q+\rho'+k$ and $t=m+p+q$. For $k=0,\pm1$ we have $|B|\le2$, so
\[
 R(m+p,q;\rho+k)
 =\frac{2|B|}{\Delta_\rho}
  \left|1-\frac{\Delta_\rho+B}{t}\right|
 =\frac{2|\rho'+k|}{\Delta_\rho}+O(1/M).
\]
Here $t\ge M$, $\Delta_\rho>1$ and $|B-(\rho'+k)|\le 1/M$, so the
error is uniform in $\rho$ and $\alpha$. Taking the minimum proves
the estimate. For $\alpha=[\overline{u,v}]$
the corresponding limit was obtained by Lin~\cite[Lemma 4.2]{L}.

We turn to the value at the golden ratio. Suppose that $\phi\notin E_\alpha$ and put
$A_k(\rho)=|(\rho+k-\phi)(1+\phi(\rho'+k))|$.
Since $\phi'=-1/\phi$, equation~\eqref{finite} gives
\[
 c_\alpha(\phi)=\frac{2}{1+\phi^2}
 \min_{\substack{\rho\in T_\alpha\\ k\in\{-1,0,1\}}}
 \frac{A_k(\rho)}{\Delta_\rho}.
\]
If $\lfloor\rho\rfloor\ge2$, both absolute factors for $k=1$ are
larger than for $k=0$. If $\lfloor\rho\rfloor=1$, the involution
in equation~\eqref{reverse} with $m=1$ and $u=v=1/\phi$
sends $k=1$ to $-1$. Thus we may omit $k=1$.
Substituting $\rho=-1/\tau'$ gives
\[
 \frac{A_0(\rho)}{\Delta_\rho}=\frac{A_0(\tau)}{\Delta_\tau},\qquad
 \frac{A_{-1}(\rho)}{\Delta_\rho}
 =\frac{|(\tau-\phi(1+\tau))(1+(1+\phi)\tau')|}{\Delta_\tau}.
\]
Consequently $c_\alpha(\phi)$ is the minimum over $\tau\in U$ of
\[
 \frac{2}{(1+\phi^2)\Delta_\tau}
 \min\bigl\{A_0(\tau),A_{-1}(\tau),
       |(\tau-\phi(1+\tau))(1+(1+\phi)\tau')|\bigr\}.
\]

\subsection*{Proof of Theorem~\ref{top} for the remaining periods}
We now complete the proof of Theorem~\ref{top}. We first evaluate
the two constants at $\ph_1$ and $\ph_2$. When $v\ge5$, a single
estimate for all other continued fractions will separate both values
from the rest of the spectrum. For $v\le3$ the largest value is
instead approached by periodic continued fractions with a digit
tending to infinity.

In the rest of this section let $\alpha=[\overline{1,v}]$ and put
\[
 s=\sqrt{v(v+4)},\qquad e=\frac{s-v}2,\qquad d=1-e,\qquad w=\frac ev.
\]
Write $P=\alpha=1+w$ and $Q=[\overline{v,1}]=v+e$. Then
\[
 T_\alpha=\{P,Q\},\quad P'=-w,\quad Q'=-e,\quad
 Q=vP,\quad Qe=v,\quad e^2=vd,\quad (Q+1)d=1.
\]
Thus $1/2<e<1$ and $w>d$. We multiply the approximation constants
by $s=Q-Q'$ to simplify the comparisons. The formula for $L_\alpha$
above gives
\[
 sL_\alpha=2d=v+2-s.
\]
Indeed, $Q$ gives $2d$ and $P$ gives $2v\min\{w,1-w\}\ge2d$.

Suppose $v\ge2$. Neither $\ph_1$ nor $\ph_2$ belongs to $E_\alpha$.
For $m=1,2$ and $k=0,\pm1$, using $\ph_m+\ph_m'=m$ and
$\ph_m\ph_m'=-1$ in~\eqref{finite} gives
\[
 \left|1-\frac{n}{s\sqrt{m^2+4}}\right|,\qquad
 n=(m+2)v+2+
 \begin{cases}
  2v((m-1)k-k^2)&\text{for }P+k,\\
  2((m-v)k-k^2)&\text{for }Q+k.
 \end{cases}
\]
For $m=1$ the possible numerators are $v+2,3v+2,5v-2$.
The closest to $\sqrt5\,s$ is $3v+2$, since
$2v+2<\sqrt5\,s<3v+2$. For $m=2$, after cancelling a factor of
two, we obtain $1,v+2,2v+1,3v-2$. If $v\ge4$, then
$v+2<\sqrt2\,s<2v+1$. Consequently
\begin{equation}\label{candidates}
 \begin{aligned}
 s c_\alpha(\ph_1)&=\frac{3v+2}{\sqrt5}-s &&(v\ge2),\\
 s c_\alpha(\ph_2)&=\min\left\{\frac{2v+1}{\sqrt2}-s,\
                           s-\frac{v+2}{\sqrt2}\right\} &&(v\ge4).
 \end{aligned}
\end{equation}
The first of these evaluations and that of $L_\alpha$ also follow
from Lin~\cite[Lemmas 4.1 and 4.2]{L}.

For $v\ge4$ the first entry in the minimum exceeds $s c_\alpha(\ph_1)$
by squaring. Subtracting $s c_\alpha(\ph_1)$ from the second gives
\[
 f(v)=2\sqrt{v(v+4)}-\frac{v+2}{\sqrt2}-\frac{3v+2}{\sqrt5}.
\]
This function is strictly concave. Both $f(4)=5\sqrt2-14/\sqrt5$
and $f(32)=31\sqrt2-98/\sqrt5$ are positive. On the other hand,
$f(33)<0$, since $2\sqrt{1221}<69.90$, $35/\sqrt2>24.74$ and
$101/\sqrt5>45.16$. Thus $c_\alpha(\ph_2)>c_\alpha(\ph_1)$ for
$4\le v\le32$, and the reverse inequality holds for $v\ge33$.
Finally, $(3v+2)/\sqrt5$ exceeds $v+2$ precisely when $v\ge4$.
Thus $c_\alpha(\ph_1)>L_\alpha$ for $v\ge4$, whereas
$c_\alpha(\ph_1)<L_\alpha$ for $v=2,3$. In particular, for $v=3$
the value $C_3=1-4/\sqrt{21}$ exceeds both comparison values,
since $L_\alpha=5/\sqrt{21}-1<C_3$.

There is also a short periodic counterexample for $v=3$.
For $\xi=[\overline{2,14}]$, formula~\eqref{finite} gives the
minimum of $|1-n/(14\sqrt6)|$ over
$n=-11,1,19,29,31,41,43,79$. The nearest to $14\sqrt6$ is $31$,
so $c_\alpha(\xi)=1-31/(14\sqrt6)>L_\alpha$.

\begin{proof}[Proof of Theorem~\ref{top}\,\textup{(i)} and of \textup{(ii)} for $v=3$]
Suppose $1\le v\le3$ and put
\[
 B=\max\{2d,2e-1\}=
 \begin{cases}
  2d& (v=1,2),\\
  2e-1& (v=3).
 \end{cases}
\]
We show that $s c_\alpha(\xi)\ge B$ forces precisely the tails
in the statement, and that each gives equality.

\emph{Digits at most $v$.}
At a digit $m$ interchange the sides if necessary, writing
$x=m+u$ with $0\le u\le y\le1$. This does not change $H$ by
Theorem~\ref{local}. The two choices $P$ and $Q$ give
\[
 sH(x,y)\le\frac{2}{x+y}
 \min\{v|x-P|\,|y-w|,\ |x-Q|\,|y-e|\}.
\]
We list all possible limiting pairs at digits $m\le v$ if
$s c_\alpha(\xi)\ge B$. Indeed, if $m$ recurs, each limit along
these cuts must give $sH(x,y)\ge B$ by continuity.

For $m=v$ the second choice gives at most $2e^2/v=2d$, with
equality only at $u=y=0$. For $v=2$ even this pair gives at most
$2e-1<2d$ by taking $P$. Thus $m=v$ can recur only for $v=1$, and then both fractions must
tend to zero at these digits.

Now let $m<v$, so $v=2$ or $3$ and $w<1/2$. For $x\le P$ we
have $m=1$. The first choice gives
\[
 sH(x,y)\le\frac{2v(w-u)|y-w|}{1+u+y}
 \le\max\{2vw^2,vw(1-w)\}=B.
\]
Indeed, the maximum occurs at $u=0$ and at one of the endpoints
$y=0,1$. The two endpoint values are $2d$ and $2e-1$, respectively.
Consequently $y=0$ is required for $v=2$, and $y=1$ for $v=3$.
If $x>P$ and $y\le w$, the condition $u\le y$ forces $m=2$, $v=3$.
In this case
\[
 sH(x,y)\le3(1+y-w)(w-y)\le3(1-w)w=2e-1,
\]
with equality only at $u=y=0$.

It remains to consider $P<x<Q$ and $y>w$. For $y\ge e$ the
second choice gives
\[
 sH(x,y)\le\frac{2(Q-P)d}{P+1}
 =\frac{2(v-1)d}{1+e}<2e-1,
\]
since $(2e-1)(1+e)=(2v-1)d$. For $w\le y\le e$ the first
bound increases with $y$ and the second decreases. They coincide
at $y=1/x$, since
\[
 v(x-P)(y-w)-(Q-x)(e-y)=(v-1)(xy-1).
\]
Here $1/Q=w$ and $1/P=e$. Evaluating at the intersection gives
\[
 sH(x,y)\le2\left(\frac{(v+1)x-v}{1+x^2}-e\right)\le2d,
\]
as $1+x^2-(v+1)x+v=(x-(v+1)/2)^2+(v+1)(3-v)/4$.
The last inequality is strict for $v=2$, and for $v=3$ we have
$2d<B$.

\emph{The form of the tail.}
By compactness, at all recurring small digits the two fractions
must tend to the indicated pair, after ordering them. A fraction
$[0,a,\ldots]$ tends to zero precisely when $a\to\infty$.
It tends to one precisely when $a=1$ eventually and the following
digit tends to infinity. Thus for $v=1,2$ the only possible small
digits sufficiently far out are isolated ones. For $v=3$ the
small digits occur in blocks $(2)$ or $(1,1)$. In each case the
digits immediately outside these blocks tend to infinity.

Call a digit greater than $v$ large. If some fixed large digit recurs,
let $M$ be the least such digit. At all sufficiently late occurrences
of $M$ both neighbours are at least $M$, since $M$ can no longer
border a small block. Thus $M\le x\le M+1$ and $y\le1/M$.
If $x\le Q+1$, testing $Q$ gives
\[
 sH(x,y)\le 2e\frac{x-Q}{x}\le\frac{2e}{Q+1}<2d.
\]
If $x>Q+1$, testing $Q+1$ gives
\[
 sH(x,y)\le2\left(1-\frac{Q+1}{M+1}\right)
              \left(d+\frac1M\right)
 =2d\left(1-\frac{Q(Q+1)}{M(M+1)}\right)<2d .
\]
Both bounds are uniform at these occurrences, a contradiction.
Hence the large digits tend to infinity. When $v=3$ two consecutive
large digits are also excluded eventually. At the second of them
in the original order we would have $x\to\infty$, $y\to0$, so that
$sR(x,y;Q+1)\to2d<B$. This proves the necessity of the stated form.

\emph{Attainment.}
At $(m,0)$ direct substitution gives
\[
 \frac{ms}{2}R(m,0;z)=
 \begin{cases}
 |1-me+vk(m-1-k)|& (z=P+k),\\
 |v-me+(m-v)k-k^2|& (z=Q+k).
 \end{cases}
\]
For $m=1$ the nearest integer to $e$ is $1$, attained with $z=P$.
Thus $sH(1,0)=2d$. For $m=2$, $v=3$ the integers compared with
$2e$ are odd, and the closest is $1$, again attained at $P$.
Hence $sH(2,0)=2e-1=sH(1,1)$, where the last equality follows
from $R(1,1;z)=R(2,0;z+1)$. These are exactly the limiting
values needed at small digits.

At large digits write the fractions on either side as $p,q$. By the
finite minimum in Theorem~\ref{local}, as $m\to\infty$ we have
\[
 sH(m+p,q)=\min\{g_v(p),g_v(q)\}+o(1),\qquad
 g_v(t)=2\min\{\dd{t-e},v\dd{t-w}\},
\]
where $\dd{a}=\operatorname{dist}(a,\Z)$. Indeed, for each of the
finitely many $z$ we have $|m+p-z|/(m+p+q)\to1$ uniformly.
For $v=1,2$ each of $p,q$ approaches the set $\{0,1\}$, and
$g_v(0)=g_v(1)=2d$. For $v=3$ both tend to $1/2$ and
$g_v(1/2)=2e-1$. This proves equality at every stated tail.

None of these tails is eventually periodic. For $v=1,2$ the constants
at $\ph_n$ tend to $L_\alpha=K_\alpha$. For $v=3$ the constants at
$[\overline{2,n}]$ tend to $(2e-1)/s=1-4/\sqrt{21}$ by the same
two limits, at the digits $2$ and $n$. In each case the maximum is
therefore approached strictly from below.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{top}\,\textup{(iii)}]
Let $v\ge5$. To prove both isolation and the assertions about equality,
it suffices to find a bound strictly below both values
in~\eqref{candidates} for every
$\xi\notin\Q\cup E_\alpha\cup E_{\ph_1}\cup E_{\ph_2}$.
We shall use the same linear bound in two different cases. Put
\[
 U(v)=\frac89+\frac{33}{113}(v-5).
\]
We first check that
\begin{equation}\label{envelope}
 \max\left\{\frac{2(Q-11/4)}7,\ \frac{33v+104}{113}-2e\right\}
 <U(v)<\min\{s c_\alpha(\ph_1),s c_\alpha(\ph_2)\}.
\end{equation}
At $v=5$ the two outer expressions are
$(3\sqrt5-1/2)/7$ and $2/\sqrt5$, respectively.
For real $v\ge5$ we have $1<ds/dv=(v+2)/s\le7/\sqrt{45}$.
The derivative of the first term on the left is $(1+ds/dv)/7$.
The derivative of the second is less than $33/113$ since $e$
increases. On the right it suffices to compare $U$ with $(3v+2)/\sqrt5-s$ and $s-(v+2)/\sqrt2$.
Both grow faster than $U$, since
\[
 \frac{1+7/\sqrt{45}}7<\frac{33}{113}<
 1-\frac1{\sqrt2}<\frac3{\sqrt5}-\frac7{\sqrt{45}}.
\]
This proves~\eqref{envelope}.

\emph{Infinitely many digits at least three.}
If infinitely many digits are at least $4$, take cuts just before
these digits. Otherwise take sufficiently late cuts before a $3$.
In the latter case the fractions on either side of the $3$ are
at least $1/4$. Thus in both cases $x=x_j\ge13/4$ and
$x+y\ge7/2$, where $y=y_j$. Testing $Q$ and $Q+1$ gives
\[
 sH(x,y)\le\frac{2}{x+y}
 \min\{|x-Q|\,|y-e|,\ |x-Q-1|\,|1+y-e|\}.
\]
Suppose first that $x\le Q$ and put $a=Q-x$.
For $y\le e$, the smaller of $a(e-y)$ and $(a+1)(1-e+y)$ is
at most $a(a+1)/(2a+1)$, as one sees by equating them.
Twice this bound is less than $a+1/2$. For $y>e$ simply use
$2a(y-e)\le2a(1-e)<a+1/2$. In either case
\[
 sH(x,y)\le\frac{Q-x+1/2}{x+y}\le\frac{2(Q-11/4)}7<U(v).
\]

If $x>Q$, at least one of $|y-e|$ and $|1+y-e|$ is at most $1/2$.
The corresponding first factor is at most $\max\{1,x-Q\}$, so
\[
 sH(x,y)\le\max\{1/x,1-Q/x\}<1.
\]
This suffices for $v\ge6$. For $v=5$ suppose $sH(x,y)\ge7/8$.
Then $x\ge8Q>40$. Both first factors are less than $x+y$, so both
second factors are at least $7/16$. Since $17/20<e<7/8$, this gives
$7/16\le e-y\le9/16$ and hence $1/4<y<1/2$.
We now use the preceding cut. As $x_{j-1}=a_j+1/x$ and
$1/y=a_j+y_{j-1}$, the pair after interchanging the sides is
$(1/y,1/x)$. Testing $Q+1$ there and using $2<1/y<4$ gives
\[
 sH(x_{j-1},y_{j-1})
 \le\frac{2(Q+1-1/y)(1-e+1/x)}{1/y+1/x}
 <5\left(\frac3{20}+\frac1{40}\right)=\frac78.
\]
Thus infinitely many cuts give a value below $U(v)$ in this case too.

\emph{Only ones and twos from some point on.}
Both digits recur. Take a $2$ immediately after a $1$ and write
$x=2+u$. A continued fraction beginning with zero followed by two
digits in $\{1,2\}$ lies in $[1/3,3/4]$. Hence at all sufficiently
late such cuts $u\ge1/(2+3/4)=4/11$ and
$4/7\le y\le3/4<e$. Testing $Q$ and using $Qe=v$ gives
\[
 sH(x,y)\le\frac{2(Q-x)(e-y)}{x+y}
 \le\frac{2(Q-26/11)(e-4/7)}{26/11+4/7}
 =\frac{33v+104}{113}-2e<U(v).
\]
Theorem~\ref{local} now gives $s c_\alpha(\xi)\le U(v)$ in both
cases. By~\eqref{finite} the constant is the same on each
$E_{\ph_i}$. The strict inequalities in~\eqref{envelope} and
the change of order proved above give all the assertions.
\end{proof}

\section{Approximating with a fixed tail}\label{sec:fixed}

In Theorem~\ref{local} we were free to choose $\rho$ and $k$ anew
at each cut. We now ask whether we can use the same tail
$\rho+k$ at every cut, as in the example with $1+\sqrt2$. For instance, for $\alpha=[\overline{1,4}]$
we might try the approximants
\[
 [a_0,\ldots,a_j,6,\overline{1,4}]\qquad (j=1,2,\ldots).
\]
Here $\rho=[\overline{4,1}]$ and $k=2$. Only the length of the
prefix taken from $\xi$ varies.

Call a pair $(\rho,k)$ admissible if $\rho\in T_\alpha$, $k\in\Z$
and $\rho+k>1$. For such a pair put
\[
 \beta_j=[a_0,\ldots,a_j,\rho+k],\qquad R_j(z)=R(x_j,y_j;z)
\]
and write
\[
 \ell_{\rho,k}(\xi)=
 \liminf_{j\to\infty}\frac{2|\xi-\beta_j|}{|\beta_j-\beta_j'|}
 =\liminf_{j\to\infty}R_j(\rho+k).
\]
Since $\beta_j\to\xi$, the discriminant argument in the proof of
Theorem~\ref{local} gives $|\beta_j-\beta_j'|\to0$.
In particular $c_\alpha(\xi)\le\ell_{\rho,k}(\xi)$.
Pejkovi\'c~\cite[after (1)]{P} left open whether there is an integer
$k$ for which
\[
 c_\alpha(\xi)=
 \min_{\substack{\rho\in T_\alpha\\ \rho+k>1}}\ell_{\rho,k}(\xi).
\]
For a fixed $k$ there are only finitely many eligible $\rho$.
Thus the question is equivalent to asking whether one admissible
pair gives equality.
For the example above, Proposition~\ref{example} shows that if
$\xi=[\overline{7,21,14}]$, the only admissible pair giving equality
is $([\overline{4,1}],2)$. The same tail is appended at every cut,
yet only the cuts immediately before a $7$ give the limiting minimum.
The corresponding approximants are
\[
 [7,21,14,6,\overline{1,4}],\qquad
 [7,21,14,7,21,14,6,\overline{1,4}],\qquad\ldots\,.
\]

Bugeaud~\cite[\S\S3.6--3.7]{B} already used $k=1$ and $k=-1$.
In particular, his example with the golden ratio shows why one
can improve on the choice $k=0$. In the preceding example even
$|k|\le1$ does not suffice.

For sufficiently small $c_\alpha(\xi)$, however, one can take $k=0$.
This follows from Bugeaud~\cite[Corollary~2.3 and the proof of
Lemma~4.1]{B}. Indeed, take approximants realizing the lower limit
and remove the longest prefix shared with $\xi$. If a nonempty
block remains before the periodic part starts, its first digit
differs from the next digit of $\xi$ and its last digit differs
from the cyclic predecessor of the period. Here we start the period
as early as possible after the common prefix. If the digits of the
period are at most $A$, Bugeaud's inequality (2.9) then bounds the
normalized error below by $1/(96B^3(B+1)^2)$, where $B=\max\{A,2\}$.
Below this bound the intervening block is eventually empty.
One of the finitely many periodic tails therefore recurs along
a subsequence. Lin~\cite[(3)]{L} states a formula with the same
minimum over periodic tails under an explicit smallness condition,
using $\mathrm{PSL}_2(\Z)$ in the definition of the orbit.

For each integer $N\ge1$ let $c_N(\xi)$ be the best value obtained
by restricting $k$ to $[-N,N]$, that is,
\[
 c_N(\xi)=\min_{\substack{\rho\in T_\alpha,\ k\in\Z,\ |k|\le N\\
                           \rho+k>1}}\ell_{\rho,k}(\xi).
\]
Here $\alpha$ is fixed. It might appear from Theorem~\ref{local}
that $N=1$ should suffice. But a value computed with $k=1$ after
interchanging $u$ and $v$ corresponds, by~\eqref{reverse}, to the
integer $m-\lfloor\rho\rfloor-1$ in the original order. This can
be arbitrarily large as the digit $m$ varies. For $\xi=[\overline{7,21,14}]$ the digit $m=7$ and the representative
$\rho=[\overline{4,1}]$ give $7-4-1=2$.

\begin{theorem}\label{fixed}
For every $\xi\notin\Q\cup E_\alpha$ there is an admissible pair
$(\rho,k)$ such that
\[
 c_\alpha(\xi)=\liminf_{j\to\infty}R_j(\rho+k).
\]
Thus $c_N(\xi)=c_\alpha(\xi)$ for all sufficiently large $N$
depending on $\alpha$ and $\xi$.
For every $N\ge1$, writing $c=c_\alpha(\xi)$ and $c_N=c_N(\xi)$, we have
\[
 c_N>c\quad\Longrightarrow\quad
 0<c_N-c\le c_1-c\le\frac{3}{N+1}.
\]
\end{theorem}

\begin{proof}
We prove the estimate first. If $c_N>c$ for every $N\ge1$, it
would give $c_1-c\le3/(N+1)$ for every $N$, hence $c_1=c$,
contrary to the case $N=1$. Thus $c_N=c$ for some $N$, and one
of the finitely many admissible pairs in this minimum attains $c$.

The idea is to start with approximants whose normalized errors tend
to $c$. If these approximants require large integers $k$, we shall
replace each of them by a nearby approximant obtainable with
$k=0,1$ or $-1$. The increase in the normalized error will be at
most $3/|k|$.

\emph{Making the tail admissible.}
By Theorem~\ref{local} we may choose a subsequence of cuts and
positive minimizing translates
$z=\rho+k$ with $R_j(z)\to c$. If $z<1$, it is the fractional part of
$\rho$, so $1/z\in T_\alpha$ by cyclically permuting the period of $\rho$. The identity
\[
 M_j(z)=M_{j-1}(a_j+1/z)
\]
moves the cut back one place without changing the ratio. At the new cut
we need only that the ratios tend to $c$. They need no longer be minima.

Relabel the indices and pass to a subsequence with $\rho$ fixed.
Write $x=x_j=m+u$, $y=y_j$, $\rho=b+f$, with integral parts $m,b$.
We now have $z>1$ and $k\le m$. Indeed, the original choices for $k$ were
$0,\pm1,m-b,m-b\pm1$, and the backward step gives $k=m$ at the new
cut. Suppose $c_N>c$. Then eventually $|k|\ge N+1$, since otherwise
a fixed admissible pair with $|k|\le N$ would recur infinitely often.

\emph{Changing the approximant.}
We keep the integer part $m$ of $x$ and use one of the two fractional
parts $f$ and $1-f$. Choose $h$ to be the one on the same side of
$1/2$ as $u$, and put $w=m+h$. This choice minimizes $|x-w|$
among the numbers with fractional part $f$ or $1-f$. Indeed, writing
$\dd{s}=\operatorname{dist}(s,\Z)$, we have
\begin{equation}\label{distance}
 e=|x-w|=|\dd{x}-\dd{z}|\le\min\{1/2,|x-z|\}.
\end{equation}
The equality follows by reflecting both fractional parts in $1/2$
if $u>1/2$. The inequality follows since distance to $\Z$ is
$1$-Lipschitz. Put $t=x+y$, $D=\rho-\rho'=|w-w'|$, $\delta=|x-z|$ and
$B=|y+z'|$. Since $|k|\ge2$, we have $B>1$. Consequently
\[
 e|y+w'|\le e(t+D+e),\qquad
 \delta B\ge e(\delta+B-e)\ge e(|t-D|-e).
\]
The first estimate follows by writing $y+w'=t+(w-x)+(w'-w)$.
The second estimate uses $(\delta-e)(B-e)\ge0$ and
$t-D=(x-z)+(y+z')$. Subtraction gives
\[
 R_j(w)-R_j(z)\le\frac{4e(\min\{t,D\}+e)}{Dt}
 \le\frac{3}{\max\{t,D\}}\le\frac3{|k|}.
\]
Indeed, $t,D>1$, and either $0<k\le m$ or $0<-k<\rho<D$.

\emph{Writing the new approximant with $|k|\le1$.}
We now keep $M_j(w)$ unchanged and move the cut one or two places
to the right. First,
$M_j(w)=M_{j+1}(1/h)$. If $h=f$, then $1/f\in T_\alpha$.
If $h=1-f$ and $f>1/2$, put $W=1/h$. Then $W>2$ and
$0<W'=1/(1+b-\rho')<1$, so $W-1\in T_\alpha$.
If $h=1-f$ and $f<1/2$, then $u>1/2$, so $a_{j+2}=1$ and
\[
 M_{j+1}(1/h)=M_{j+2}(1/f-1),\qquad 1/f-1>1.
\]
Each of these changes of cut preserves the ratio for $w$. Thus one
of the finitely many admissible pairs with $|k|\le1$ occurs
infinitely often at indices tending to infinity. Its lower limit is at
most $c+3/(N+1)$. This proves the estimate for $c_1$ and hence
the existence of a fixed tail.
\end{proof}

\subsection*{When the first digit can be left unchanged}
Write $c_0(\xi)=\min_{\rho\in T_\alpha}\ell_{\rho,0}(\xi)$.
We give an explicit range in which $c_0(\xi)=c_\alpha(\xi)$.
Its endpoint depends only on the comparison value $L_\alpha$.

\begin{corollary}\label{unchanged}
For every $\xi\notin\Q\cup E_\alpha$ we have
\[
 c_\alpha(\xi)<\frac{L_\alpha^2}{2(1+L_\alpha)}
 \quad\Longrightarrow\quad c_0(\xi)=c_\alpha(\xi).
\]
For each $\alpha=[\overline{1,v}]$, $v\ge1$, the implication fails
if $<$ is replaced by $\le$.
\end{corollary}

\begin{proof}
Put $\lambda=L_\alpha/2$. For $\rho\in T_\alpha$ write
$b=\lfloor\rho\rfloor$ and $\Delta=\rho-\rho'$.
Applying the formula of Section~\ref{sec:values} to $\rho$ and to
$b-\rho'\in T_\alpha$ gives
\[
 \dd{\rho'}\ge\lambda\Delta,\qquad
 \dd{\rho}\ge\lambda\Delta .
\]
Choose cuts tending to infinity with $H(x_j,y_j)\to c_\alpha(\xi)$.
At each cut take a minimizing translate $z=\rho+k$ in the original
order, so $R_j(z)=H(x_j,y_j)$. Here $\rho$ and $k$ may depend on $j$.
Suppose that $k\ne0$ and $\lfloor z\rfloor\ne\lfloor x_j\rfloor$.
Then $x_j$ lies outside the unit interval containing $z$, while $z'$
lies outside $[-1,0]$, which contains $-y_j$. Hence
\[
 a=\frac{|x_j-z|}{\Delta}\ge\lambda,\qquad
 b_1=\frac{|y_j+z'|}{\Delta}\ge\lambda.
\]
Since $x_j+y_j\le\Delta(1+a+b_1)$, we obtain
\[
 R_j(z)\ge\frac{2ab_1}{1+a+b_1}\ge\frac{2\lambda^2}{1+2\lambda}
 =\frac{L_\alpha^2}{2(1+L_\alpha)}.
\]
The middle inequality follows by monotonicity in both variables.
Under the strict inequality in the statement, eventually either
$k=0$ or the integer parts agree. In the latter case
\[
 M_j(z)=M_{j+1}\bigl(1/(\rho-b)\bigr),\qquad 1/(\rho-b)\in T_\alpha .
\]
In both cases we have an unmodified periodic tail. Since $T_\alpha$
is finite, one such tail recurs on a subsequence and its lower limit
is $c_\alpha(\xi)$.

For sharpness let $\alpha=[\overline{1,v}]$ and use $P,Q,s,e,d,w$
from Section~\ref{sec:values}. Put
\[
 t=v+2,\qquad \xi=[t,1,t,2,t,3,\ldots].
\]
The unbounded digits ensure that $\xi\notin E_\alpha$. At the
repeated digits $t$ we have $(x_j,y_j)\to(t,0)$. At the intervening
digits we have $x_j\to\infty$ and $y_j\to1/t$. Thus, using $Qe=v$
and $Pe=1$, the limits of $(ts/2)R_j(z)$ are
\[
 \begin{array}{c|cc}
     &z=Q&z=P\\ \hline
 t   & e(2-e)&te-1\\
 \text{intervening digits}&te-1&te-v=e(2-e).
 \end{array}
\]
The two columns agree for $v=1$, when $P=Q$. Their minimum is
$e(2-e)=1-d^2>d^2$. At the digits $t$ the choice $z=Q+1$ gives
$(t-Q-1)(1-e)=d^2$ on the same scale. As $L_\alpha=2d/s$
and $t=s+2d$, we have
\[
 c_\alpha(\xi)\le\frac{2d^2}{ts}
 =\frac{L_\alpha^2}{2(1+L_\alpha)}<c_0(\xi).
\]
The implication just proved forces equality in the first inequality.
\end{proof}

The same example gives the best possible bound if we know only
that the digits in the period of $\alpha$ are at most $v$.
Indeed, every infinite continued fraction $[0,a_1,a_2,\ldots]$
with $1\le a_i\le v$ lies between
$[0,\overline{v,1}]=w$ and $[0,\overline{1,v}]=e$ by the
alternating order of continued fractions. This applies to the
fractional part of $\rho$ and to $-\rho'$ for every $\rho\in T_\alpha$.
Thus $\Delta_\rho\le v+2e=s$ and $\dd{\rho'}\ge d$, since $w>d$.
It follows that $L_\alpha\ge2d/s$, with equality for
$\alpha=[\overline{1,v}]$. Since $L^2/(2(1+L))$ increases with
$L>0$, the largest uniform threshold is
\[
 \frac{2d^2}{ts}=\frac8{ts(t+s)^2}\sim\frac2{v^4}
 \qquad(v\to\infty).
\]

\subsection*{An example for every positive integer}
We return to $P=[\overline{1,4}]$ and $Q=[\overline{4,1}]=4P$.
To prescribe any integer $k\ge1$, take $M=k+5$ in the following
proposition. The only admissible pair giving equality then has tail
$Q+k=[M-1,\overline{1,4}]$.

\begin{proposition}\label{example}
Let $\alpha=P=[\overline{1,4}]$, $Q=4P$ and
$\xi_M=[\overline{M,3M,2M}]$, where $M\ge6$ is an integer.
The unique pair $(\rho,k)\in T_\alpha\times\Z$ with $\rho+k>1$ and
$\ell_{\rho,k}(\xi_M)=c_\alpha(\xi_M)$ is $(Q,M-5)$.
\end{proposition}

\begin{proof}
We have $T_\alpha=\{P,Q\}$ and $\xi_M\notin E_\alpha$.
For a fixed tail $\rho+k$ there are just three positions to
consider. If $r$ runs through the three rotations of the period
read forwards, then $\ell_{\rho,k}(\xi_M)$ is the least of the
three values $R(r,-r';\rho+k)$ by~\eqref{error} and continuity. By Theorem~\ref{local}
and continuity of $H$, it suffices to find all translates minimizing
$R$ over these three limiting pairs. Write a limiting pair as
$(m+u,v)$ with $m=M,3M$ or $2M$. Here $0<u,v<1/M$.
For $\rho=P,Q$ put $b=\lfloor\rho\rfloor$. Then $b-\rho'=\rho$.
The two roots of the quadratic in $k$ satisfy
\[
 0<-v-\rho'<1,\qquad m-b-1<m+u-\rho<m-b
\]
since $-\rho'=\rho-b>1/5$.

Thus only $0,1,m-b-1,m-b$ can minimize the ratio. By the
identity~\eqref{reverse} it suffices to test $k=0,1$ in the
two orders $(p,q)=(u,v),(v,u)$.

Put $Z=Q+1=3+\sqrt8$, $d=Z'=3-\sqrt8$ and $D=Z-d$.
We show that only $z=Z$ at $m=M$ can give a value of
$DR(m+p,q;z)/2$ below $d-1/(2M)$. This will leave only the two orders at $M$ to compare.
For $z=P,Q$, respectively, lower bounds are
\[
 \frac{4(m-5/4)}{m+1/3}\left(\frac15-\frac1M\right),\qquad
 \frac{m-5}{m+1/3}\left(\frac45-\frac1M\right),
\]
since $1/5<-P'<1/4$, $-Q'>4/5$ and $p,q<1/M$.
Both bounds increase with $m$ and agree at $m=M$, where they equal
\[
 \frac{M-5}{M+1/3}\left(\frac45-\frac1M\right)
 \ge \frac35-\frac3M\ge\frac{11}{60}-\frac1{2M}>d-\frac1{2M}.
\]
Here both weak inequalities reduce to $M\ge6$.
For $z=P+1$ the same scaled ratio exceeds $3(m-9/4)/(m+1/3)>1$.

Since $Zd=1$ and $Z+d=6$, the remaining value satisfies
\[
 T_m(p,q):=\frac D2 R(m+p,q;Z)
 =\frac{(m+p-Z)(q+d)}{m+p+q}
 =d+\frac{(m+p-6)q-1}{m+p+q}.
\]
For $m=2M,3M$ this is at least $d-1/(2M)$. At $m=M$ the forward
fraction $u$ starts with $[0,3M,\ldots]$ and $v$ with $[0,2M,\ldots]$.
Thus $u<1/(3M)<v$, and
\[
 T_M(u,v)-T_M(v,u)=\frac{(M-6)(v-u)}{M+u+v}\ge0.
\]
Since $(M+v-6)u<1/3$ and $u+v<1$, we obtain
\[
 T_M(v,u)<d-\frac{2}{3(M+1)}<d-\frac{1}{2M}.
\]
The minimum therefore occurs at $M$ with $Q+1$ in the interchanged
order. Returning to the original order by~\eqref{reverse} gives
\[
 R(M+v,u;Q+1)=R(M+u,v;Q+M-5),
\]
since $4-Q'=Q$ and $M-\lfloor Q\rfloor-1=M-5$.
Only for $M=6$ do both orders give the same minimum, and then both
give the same pair $(Q,1)$.
\end{proof}

\section{The size of the integer \texorpdfstring{$k$}{k}}\label{sec:prescribe}

Proposition~\ref{example} gives numbers $\xi$ for which the first
digit of the appended tail must be large. We now show that this
can happen for every $\alpha$. We first locate the corresponding
values of $c_\alpha(\xi)$ in the spectrum.

Let $\kappa_\alpha(\xi)$ be the least $|k|$ among admissible pairs
with $\ell_{\rho,k}(\xi)=c_\alpha(\xi)$. Taking
$N=\kappa_\alpha(\xi)-1$ in Theorem~\ref{fixed} when
$\kappa_\alpha(\xi)>1$ gives
\[
 \kappa_\alpha(\xi)\bigl(c_1(\xi)-c_\alpha(\xi)\bigr)\le3.
\]
Thus a large $\kappa_\alpha(\xi)$ forces $c_1(\xi)$ to be close to
$c_\alpha(\xi)$. We shall prove that, as $\kappa_\alpha(\xi)$
tends to infinity with $\alpha$ fixed, $c_\alpha(\xi)$ approaches
$L_\alpha=\lim_{m\to\infty}c_\alpha(\ph_m)$ from below. To give a sharp bound we need to know which of $0$ and $1$
is nearer to $-\rho'$ when $\rho$ gives the minimum in the formula
for $L_\alpha$.

Write $g_\rho=-\rho'$ and put
\[
 A=\min_{\rho\in T_\alpha}\frac{g_\rho}{\Delta_\rho},\qquad
 B=\min_{\rho\in T_\alpha}\frac{1-g_\rho}{\Delta_\rho},\qquad
 \lambda=\min\{A,B\}.
\]
Then $2\lambda=L_\alpha$. In particular, $A$ and $B$ correspond
to measuring the distance of $g_\rho$ from $0$ and $1$, respectively.
They cannot be equal. Indeed, all the representatives lie in the
same quadratic field. For suitable $\rho,\sigma\in T_\alpha$ we have
$A=-\rho'/\Delta_\rho$ and $B=(1+\sigma')/\Delta_\sigma$.
Conjugation therefore gives $A'=1-A$ and $B'=-1-B$.

Let $\varepsilon$ denote the endpoint giving the smaller minimum.
Thus $\varepsilon=0$ if $A<B$ and $\varepsilon=1$ if $B<A$.
Call $\rho\in T_\alpha$ a minimizer if
$|\rho'+\varepsilon|/\Delta_\rho=\lambda$. Let $\rho_0$ be the
largest minimizer and write $b_0=\lfloor\rho_0\rfloor$.
Put $Z_0=\rho_0+\varepsilon$.

\begin{theorem}\label{location}
Fix $\alpha$. Suppose $\xi\notin\Q\cup E_\alpha$ and $\kappa_\alpha(\xi)$
is sufficiently large in terms of $\alpha$. Every admissible pair
$(\rho,k)$ attaining $c_\alpha(\xi)$ then satisfies
\[
 \rho=b_0-\rho_0',\qquad k>0,\qquad
 0<L_\alpha-c_\alpha(\xi)\le
 \frac{L_\alpha Z_0}{k+\lfloor Z_0\rfloor}.
\]
The constant $L_\alpha Z_0$ cannot be decreased, even if $\xi$ is restricted to
quadratic irrationals of least period length at most five.
\end{theorem}

Thus, for any $\delta>0$, the least possible $|k|$ is bounded in
terms of $\alpha,\delta$ whenever $c_\alpha(\xi)\notin(L_\alpha-\delta,L_\alpha)$.
We prove the bound first. The examples in Theorem~\ref{forced}
will give sharpness.

\begin{proof}[Proof of the bound in Theorem~\ref{location}]
Choose any admissible pair giving equality. Since $\rho+k>1$ and
$T_\alpha$ is finite, negative values of $k$ have bounded absolute
value for fixed $\alpha$. We may therefore write
$z=\rho+k$, where $k>0$. Put $\rho=b+f$, $b=\lfloor\rho\rfloor$,
$D=\rho-\rho'$ and $c=c_\alpha(\xi)$. Since $k\ge\kappa_\alpha(\xi)$,
we may take $k$ sufficiently large in terms of $\alpha$.

Take cuts with $R_j(z)\to c$. The digits $m=\lfloor x_j\rfloor$ are
bounded along these cuts. Otherwise a subsequence would give
$c\ge2(k-1)/D>2$, since $|x_j-z|/(x_j+y_j)\to1$ and
$y_j+z'>k-1$. This contradicts $c\le2$, which follows by using
$R(x_j,y_j;\rho)\le2|1/x_j-1/\rho|\le2$ at every cut.
Pass to a subsequence with $m$ fixed and $(x_j,y_j)\to(x,v)=(m+u,v)$.
By Theorem~\ref{local} and continuity,
\[
 c\le H(x,v)\le R(x,v;z)=c.
\]
Since $\kappa_\alpha(\xi)>1$, we have $c_1(\xi)>c$.
Suppose that along a subsequence the normalized errors of another
sequence of approximants tend to $\ell$. If these approximants can
be obtained at cuts tending to infinity from admissible pairs with
$|k|\le1$, then $\ell\ge c_1(\xi)>c$. Indeed, one such pair recurs
on a further subsequence, so its lower limit over all cuts is at
most $\ell$.
We use two comparisons of this kind. The first shows that $x$ and
$z$ are both within $1/2$ of the integer $p$ separating them.
The second compares $z$ with its reflection in $p$.

\emph{Locating the nearest integer.}
The floor and ceiling test of Theorem~\ref{local} gives
$\eta=k-m+b\in\{-1,0,1\}$, since the other root $-v-\rho'$ lies in
$(-1,1)$. If $\eta=0$ then $z=m+f$, which gives $k=0$ at the next cut
since $1/f\in T_\alpha$. This is impossible. For the other two
possibilities write $x=p-\eta r$ and $z=p+\eta d$, where
\[
 \begin{array}{c|ccc}
 \eta & p & r & d\\ \hline
  1&m+1&1-u&f\\
 -1&m&u&1-f
 \end{array}
\]
Here $p$ is the integer separating $x$ and $z$, with $x=p$
allowed in the limit. Put $a=p+v$ and $q=D-\eta d$, so that $z'=p-q$.
The root test also gives $r+d=|x-z|<1$, since $k$ is a floor or
ceiling of $x-\rho$. The translate $m+f=z-\eta$ gives the pair
$(1/f,0)$ at the next cut. Its limiting error is therefore strictly
greater than $c$. Comparing the two ratios gives
\[
 (r+d)(a-q)<(1-r-d)(a-q-\eta).
\]
Dividing by $a-q$ and using $a\ge k+b$ and $q=O_\alpha(1)$ gives $r+d\le1/2+O_\alpha(1/k)$.
There are only finitely many possible $d$, all positive and different
from $1/2$. Thus both $r$ and $d$ are strictly less than $1/2$ for
large $k$.

\emph{Reflection in $p$.}
The point $w=p-\eta d$ now agrees with the choice $m+h$ in
\eqref{distance} along all sufficiently late cuts of our subsequence.
Indeed $u$ is strictly on one side of $1/2$, even if $u=0$ or $1$.
We have $w'=p+q$. The changes of cut in the proof of
Theorem~\ref{fixed} give $R(x,v;w)\ge c_1(\xi)>c$.
Comparing $R(x,v;z)$ with $R(x,v;w)$ gives the equivalent inequalities
\[
 (d+r)(a-q)<|d-r|(a+q),\qquad
 a\min\{d,r\}<q\max\{d,r\}.
\]
If $r\ge d$, then $ad<qr\le q$. This is impossible for large $k$,
since $a\ge k+b$, $d$ is bounded away from zero and $q=O_\alpha(1)$.
Thus $r<d$ and $ar<dq$, also when $r=0$. In particular
$r=O_\alpha(1/k)$.

It follows that
\[
 c=\frac{2(d+r)(a-q)}{D(a-\eta r)}
   =\frac{2d}{D}+O_\alpha(1/k).
\]
For $\tau=b-\rho'\in T_\alpha$ we have $\tau'=-f$,
$\Delta_\tau=D$ and $\dd{\tau'}=d$. Hence $2d/D\ge L_\alpha$.
In the opposite order, Theorem~\ref{local} gives
\[
 c\le \min_{\substack{\sigma\in T_\alpha\\s=0,\pm1}}
 R(m+v,u;\sigma+s)=L_\alpha+O_\alpha(1/k).
\]
Indeed $m=k+O_\alpha(1)$ and $u$ is within $r$ of $0$ or $1$,
so in either case minimizing $|u+\sigma'+s|$ over $s=0,\pm1$
gives $\dd{\sigma'}+O_\alpha(1/k)$. Since $2d/D$ takes only finitely many
values, it equals $L_\alpha$ for all sufficiently large $k$.
Thus $\tau$ is a minimizer, $\varepsilon=(1-\eta)/2$ and
$q=\tau+\varepsilon$.

\emph{Identifying the representative.}
For each minimizer $\sigma$ let $Z=\sigma+\varepsilon$ and
$e=|\sigma'+\varepsilon|$. Since $e/(Z+\eta e)=\lambda$,
we have $e/Z=\lambda/(1-\eta\lambda)$, independent of $\sigma$. In the opposite order we have
\[
 R(m+v,u;\sigma-\eta)
   =L_\alpha\,\frac{a-Z}{a-\eta r}\left(1+\frac re\right).
\]
Indeed $m=p-1+\varepsilon$ and $u=1-\varepsilon-\eta r$.
For large $k$ the positive factor $a-Z$ decreases strictly with $Z$
and $1+r/e$ is nonincreasing. At $\sigma=\tau$ the expression equals
$c$ by~\eqref{reverse}. Since $c=H(x,v)$, no smaller value is possible.
Thus $\tau=\rho_0$. Hence $b=b_0$,
$\rho=b_0-\rho_0'$ and $q=Z_0$.

Finally we average the ratios for $z$ and its reflection $w$.
Since $r<d$ the terms involving $ar$ cancel, giving
\[
 \frac{2d}D\left(1-\frac qa\right)
 \le c
 <\frac{R(x,v;z)+R(x,v;w)}2
 =\frac{2(da-rq)}{D(a-\eta r)}
 \le\frac{2d}D.
\]
The first inequality follows from $(d+r)/(a-\eta r)\ge d/a$.
The last follows from $q>\eta d$. Now $2d/D=L_\alpha$ and
$q=Z_0$, so $0<L_\alpha-c\le L_\alpha Z_0/a$. This proves the
bound since $a=k+b_0+\varepsilon+v\ge k+\lfloor Z_0\rfloor$.
\end{proof}

\subsection*{Prescribing the value of \texorpdfstring{$k$}{k}}
Our examples are periodic. In each period we put a large digit $M$
between two still larger digits, $hM$ to its right and $tM$ to
its left, with $h>t$. When $\varepsilon=0$ we insert a $1$ on each
side of $M$. This makes the fractions read outwards from $M$ close
to $1$ instead of $0$. In both cases the inequality $h>t$ will
make the minimum occur at $M$ with the two sides interchanged.
On returning to the original order by~\eqref{reverse}, we obtain
an integer $k$ close to $M$.

Put $Z_0^*=1/|\rho_0'+\varepsilon|$.
\begin{theorem}\label{forced}
Let $t=3-\varepsilon$ and fix an integer $h>t$. For all integers
$M$ sufficiently large in terms of $\alpha$ and $h$, put
\[
 \xi_M=
 \begin{cases}
  [\overline{M,hM,2M}]       &\text{if }B<A,\\
  [\overline{M,1,hM,3M,1}]   &\text{if }A<B,
 \end{cases}
 \qquad K=M-b_0+1-2\varepsilon.
\]
Then $\xi_M\notin E_\alpha$ and the unique admissible pair satisfying
$\ell_{\rho,k}(\xi_M)=c_\alpha(\xi_M)$ is $(b_0-\rho_0',K)$. Moreover,
\[
 c_N(\xi_M)=
 \begin{cases}
 c_1(\xi_M)&(1\le N<K),\\
 c_\alpha(\xi_M)&(N\ge K).
 \end{cases}
\]
As $M\to\infty$ we have
\[
 \begin{aligned}
 M\bigl(c_1(\xi_M)-c_\alpha(\xi_M)\bigr)
   &\longrightarrow\frac{2}{\Delta_{\rho_0}}\left(\frac1t-\frac1h\right),\\
 M\bigl(L_\alpha-c_\alpha(\xi_M)\bigr)
   &\longrightarrow L_\alpha\left(Z_0-\frac{Z_0^*}{h}\right).
 \end{aligned}
\]
\end{theorem}

Thus, when $N$ increases from $1$ to $K$, the best value available
with $|k|\le N$ changes just once, at $N=K$.

\begin{proof}
\emph{The minimizing representatives.}
We first record a relation between the two quantities which will
occur in the coefficient of $1/M$.
For each minimizer $\rho$ put $Z=\rho+\varepsilon$,
$d=|\rho'+\varepsilon|$ and $Z^*=1/d$. We have $d<1/2$, since the
other choice of $\varepsilon$ gives a larger quotient. The number
$\tau=Z^*-\varepsilon$ is reduced and belongs to $E_\alpha$.
Indeed, $\tau=-1/\rho'$ if $\varepsilon=0$, and
$\tau=1/(1+\rho')-1$ if $\varepsilon=1$.
We have $|\tau'+\varepsilon|=1/Z$ and
$\Delta_\tau=\Delta_\rho/(Zd)$. Thus $\tau$ is also a minimizer and
\[
 ZZ^*=\frac{1-\lambda}{\lambda}\quad(\varepsilon=0),\qquad
 ZZ^*=\frac{1+\lambda}{\lambda}\quad(\varepsilon=1).
\]
In particular $Z^*\le Z_0$. Also $1/Z=|\tau'+\varepsilon|<1/2$,
so in the case $\varepsilon=0$ every minimizer satisfies $\rho>2$.

\emph{Comparison of the positions in the period.}
For large $M$ each displayed period is primitive since $M$ occurs
just once, and $\xi_M\notin E_\alpha$ since $M$ exceeds all the digits
of the period of $\alpha$. For a fixed translate the lower limit is
the least of the limits at the different positions in the period
read forwards. At a digit $m$ let $u,v$ be the fractions starting
with zero and reading away from $m$ to the right and left, respectively.
We must test $(p,q)=(u,v),(v,u)$ and $k=0,\pm1$ in
$R(m+p,q;\rho+k)$. By strict concavity between the roots and strict
monotonicity outside them, every minimizing translate occurs among
these choices, after applying~\eqref{reverse} if necessary.

When $A<B$, each of the two digits $1$ has large neighbours,
so $(x,y)\to(1,0)$ in both orders.
For $k=0,1,-1$, respectively, the limiting values of $R/2$ for a
given $\rho$ are
\[
 \frac{(\rho-1)g_\rho}{\Delta_\rho},\quad
 \frac{\rho(1-g_\rho)}{\Delta_\rho},\quad
 \frac{|2-\rho|(1+g_\rho)}{\Delta_\rho}.
\]
The first is at least $B$ by evaluating $B$ at $-1/\rho'$.
The second is at least $\rho B$. The third exceeds $A$ since
$\dd{\rho}/\Delta_\rho\ge\lambda$ by considering
$\lfloor\rho\rfloor-\rho'$. Thus at the digits $1$ all limiting
values of $R/2$ exceed $\lambda$.

At a large digit $m=aM$, let $b_*M$ be the next large digit on the
side defining $q$. Put $i=0$ for direct adjacency and $i=1$ if a
single $1$ intervenes. Then $q=i+(1-2i)/(b_*M)+O(M^{-2})$.
Indeed, $q$ is either $1/(b_*M+O(1))$ or
$1/(1+1/(b_*M+O(1)))$. The limit of $R/2$ is
$|i+\rho'+k|/\Delta_\rho$, which is at least $\lambda$.
Equality requires a minimizing $\rho$ and $k=\varepsilon-i$.
For these choices $Z=\rho+\varepsilon$ and
$\rho'+\varepsilon=(2\varepsilon-1)d$, so
\[
 \begin{aligned}
 \frac{R(m+p,q;\rho+k)}{2\lambda}
 &=\left(1-\frac{Z+q-i}{m+p+q}\right)
              \frac{|\rho'+\varepsilon+q-i|}{d}\\
 &=1+\frac{-Z/a+(2\varepsilon-1)(1-2i)Z^*/b_*}{M}
             +O_{\alpha,h}(M^{-2}).
 \end{aligned}
\]
At $m=M$ we have $a=1$ and $i=1-\varepsilon$, so the coefficient
of $1/M$ is $-Z+Z^*/b_*$. In the order $(v,u)$ the second fraction
is $u$, which looks to the right, giving $b_*=h$. In the order
$(u,v)$ it is $v$, which looks to the left, giving $b_*=t$.
The first two columns below give the coefficient of $1/M$ in
the two orders at $M$. The last column gives a lower bound at
the other large digits, in either order.
\[
 \begin{array}{c|ccc}
 & (v,u)\text{ at }M &(u,v)\text{ at }M &\text{lower bound for }m\ne M\\ \hline
 B<A&-Z+Z^*/h&-Z+Z^*/2&-Z_0/2\\
 A<B&-Z+Z^*/h&-Z+Z^*/3&-7Z_0/12
 \end{array}
\]
In the first row $a\ge2$ away from $M$ and the term $Z^*/b_*$ is
positive, so the last bound is strict. In the second row a negative
term $-Z^*/b_*$ occurs only between $3M$ and $hM$, giving a lower
bound of $-Z_0(1/3+1/h)\ge-7Z_0/12$.

We first compare the choices available in the original order
with $|k|\le1$. The first two columns both decrease strictly with
$Z$ since $ZZ^*$ is constant. At $Z_0$ the second column is at most
$-Z_0/2$ in the first row and at most $-2Z_0/3$ in the second.
In either case it is strictly smaller than the coefficient at any
other large digit. Thus $c_1(\xi_M)$ is attained only at $M$ with
$\rho=\rho_0$ and $k=2\varepsilon-1$. This choice is admissible
since $\rho_0>2$ when $\varepsilon=0$.

Allowing both orders gives a smaller minimum, since $h>t$.
It is attained only in the first column at $Z_0$. These strict
comparisons of first-order terms suffice for large $M$ since the
number of tests is fixed. The minimizing choice in the order
$(v,u)$ is again $\rho=\rho_0$, $k=2\varepsilon-1$. In the original
order it requires $k=K$. Indeed, by~\eqref{reverse}
\[
 R(M+v,u;\rho_0+2\varepsilon-1)
   =R(M+u,v;b_0-\rho_0'+K),
 \qquad K=M-b_0+1-2\varepsilon.
\]
This gives the unique pair in the original order. Subtracting the
respective expansions and using $\lambda Z_0^*=1/\Delta_{\rho_0}$
proves both limits.

\emph{The remaining integers with $1<|k|<K$.}
Uniqueness rules out equality with $c_\alpha(\xi_M)$ for $|k|<K$.
To prove that $c_N(\xi_M)=c_1(\xi_M)$ for every $1\le N<K$, we must
also rule out values strictly between $c_\alpha(\xi_M)$ and
$c_1(\xi_M)$.
Suppose for infinitely many $M$ that some admissible pair with
$1<|k|<K$ gives a value below $c_1(\xi_M)$. Pass to a subsequence
with $\rho$ and the position in the period fixed. At a digit $1$
even the unrestricted minimum has limit greater than $2\lambda$, by
the comparison in both orders above, whereas $c_1(\xi_M)\to2\lambda$. Thus $m=aM$. A fixed $k$ is impossible, since equality in
the limiting estimate $|i+\rho'+k|/\Delta_\rho\ge\lambda$ requires
$k=\varepsilon-i$. We may therefore take $k\to+\infty$.

Since $R(m+u,v;\rho+k)$ stays bounded, $|m+u-\rho-k|/(m+u+v)=O(1/k)$.
It follows that $m\sim k$ and $m-k=O(1)$. As $k<K=M+O(1)$, we have
$m=M$. Write $b=\lfloor\rho\rfloor$. By~\eqref{reverse} we obtain a bounded
integer $k'=M-b-k$ and a representative $\tau=b-\rho'$ in the other
order. We may take $k'$ constant on a subsequence. The limiting
value must be $2\lambda$, since both $c_\alpha(\xi_M)$ and
$c_1(\xi_M)$ tend to $2\lambda$. At $M$ in this order $i=1-\varepsilon$,
so $\tau$ is a minimizer and $k'=2\varepsilon-1$. Hence
$b=\lfloor\tau\rfloor\le b_0$, giving $k=M-b+1-2\varepsilon\ge K$,
a contradiction.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{location}]
Given a sufficiently large positive integer $k$, take
$M=k+b_0-1+2\varepsilon$. Then $\kappa_\alpha(\xi_M)=k$.
For each fixed $h>t$, Theorem~\ref{forced} gives
$k(L_\alpha-c_\alpha(\xi_M))\to L_\alpha(Z_0-Z_0^*/h)$, since
$k/M\to1$. This gives a lower bound for the limit inferior of
$k\sup_{\kappa_\alpha(\xi)=k}(L_\alpha-c_\alpha(\xi))$. Letting $h$ tend
to infinity and using the upper bound in Theorem~\ref{location} gives
\[
 \lim_{k\to\infty} k\!
 \sup_{\kappa_\alpha(\xi)=k}\bigl(L_\alpha-c_\alpha(\xi)\bigr)
 =L_\alpha Z_0 .
\]
The same proof works with the supremum restricted to quadratic
irrationals of least period length at most five.
\end{proof}

To see how much we can lose by imposing $|k|\le N$, we choose
an example for which the required integer is $N+1$. Fix an integer $h>t$ and put
$M=N+b_0+2\varepsilon$. Then $K=N+1$, so for all sufficiently
large $N$ we have $c_N(\xi_M)=c_1(\xi_M)$. Since $N/M\to1$,
Theorem~\ref{forced} gives
\[
 \lim_{N\to\infty}N\bigl(c_N(\xi_M)-c_\alpha(\xi_M)\bigr)
 =\frac{2}{\Delta_{\rho_0}}\left(\frac1t-\frac1h\right).
\]
For each $N$ take the supremum over all real quadratic irrationals
$\xi\notin E_\alpha$ of least period length at most five. The
resulting lower bound for the limit inferior holds for every fixed
$h>t$. Letting $h$ tend to infinity gives
\[
 \liminf_{N\to\infty} N\sup_\xi\bigl(c_N(\xi)-c_\alpha(\xi)\bigr)
 \ge \frac{2}{t\Delta_{\rho_0}} .
\]
Thus for each fixed $\alpha$ the order $1/N$ in Theorem~\ref{fixed}
is optimal uniformly in $\xi$, even under this restriction on the
period length.

\subsection*{The least possible bound on the period length}
The periods in Theorem~\ref{forced} have length three or five. The
next result shows that five is the least bound that works for every
$\alpha$.

\begin{proposition}\label{short}
For $\alpha=\ph_2$ and every real quadratic irrational $\xi\notin E_\alpha$
of least period length at most four, $\kappa_\alpha(\xi)\le2$.
The bound $2$ is attained.
\end{proposition}

\begin{proof}
Here $T_\alpha=\{\rho\}$ with $\rho=2+f$ and $f=\sqrt2-1=-\rho'$.
Choose a position in the period read forwards and an admissible
integer $k$ such that the limiting pair $(m+u,v)$ at this position
gives $R(m+u,v;\rho+k)=c_\alpha(\xi)$. Such a choice exists by Theorem~\ref{fixed} and periodicity.
Since $k\ge-1$, we need only consider $k\ge3$. In this case it
suffices to find another pair giving the same minimum with $|k|\le2$.
By Theorem~\ref{local} and its proof, the only possibilities are
$m-2,m-3,m-1$. For $k=m-2$ the translate $m+f$ gives $k=0$ at
the next cut, since $1/f=\rho$.

If $k=m-3$, then $m\ge6$ and $u<f$ by the floor and ceiling test.
Omit the common factor $2/((m+u+v)(\rho-\rho'))$. The difference between the values at
$m-3$ and $m-2$, in that order, is
\[
 \begin{aligned}
 &(1+u-f)(m+v-3-f)-(f-u)(m+v-2-f)\\
 &\hspace{12mm}\ge (1-2f)(m-2-f)-(1-f)>0.
 \end{aligned}
\]
The last inequality already holds at $m=6$.

Suppose $k=m-1$, so $m\ge4$. For $u\le1/2$, changing to $m-2$
decreases both factors since $|u-f|<1/2$. For $v\le1/2$, the choice $k=0$
is better, since $|v-f|\le f<1+f-u$ and
$0<m+u-2-f<m+v-1-f$. Thus both neighbours of $m$ must be $1$.
Up to rotation the period is $(m,1)$, $(m,1,1)$ or $(m,1,a,1)$
for some $a\ge1$. In each case reading from $m$ in either direction
gives the same sequence, so $u=v$. By~\eqref{reverse} the choice
$k=-1$ therefore gives the same value in the original order.

For sharpness take $\xi=[\overline{5,32,31}]$. For each cyclic rotation
let $\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ be
the product of the digit matrices
$\left(\begin{smallmatrix}n&1\\1&0\end{smallmatrix}\right)$ in that order.
The two roots of $cX^2+(d-a)X-b=0$ are $x$ and $-y$, where
$(x,y)$ is the limiting pair at this position. Hence $x-y=(a-d)/c$,
$xy=b/c$ and $c(x+y)=\sqrt{(a+d)^2+4}$, since the determinant is
$-1$. Substituting $\rho=1+\sqrt2$ gives $R(x,y;\rho+k)=|1-J/T|$,
where
\[
 J=(k+1)(a-d)+b-c((k+1)^2-2),\qquad
 T=\sqrt{2((a+d)^2+4)}=\sqrt{50561576}.
\]
The table lists $J$ for each initial digit $m$ and each $k$ still
to be considered.
\[
 \begin{array}{c|rrrr}
 m\backslash k&-1&0&1&2\\ \hline
 5 &2147&6118&8103&8102\\
 32&1305&6115&10613&14799\\
 31&478&5335&9870&14083
 \end{array}
\]
Since $7110<T<7111$, the closest entry is $8102$, in the column
$k=2$. The upper bound just proved shows that this comparison suffices.
\end{proof}

\section{Restricting the set of quadratic irrationals}\label{sec:tests}

For fixed $\alpha$ the values $c_\alpha(\xi)$ at quadratic irrationals
$\xi\notin E_\alpha$ are dense in the spectrum. To see this, apply
Parkkonen and Paulin~\cite[Theorem 4.8]{PP} in the hyperbolic plane
to $\mathrm{PGL}_2(\Z)$, a finite extension of the modular group.
Take the full stabilizer of the geodesic joining $\alpha$ to
$\alpha'$ and the horoball $\operatorname{Im} z\ge1$ at infinity.

The translates of this geodesic are semicircles with endpoints
$\beta,\beta'$ for $\beta\in E_\alpha$. When the radius
$r=|\beta-\beta'|/2$ is less than $1$, the distance to the horoball
is $\log(1/r)$. This gives the factor $2/|\beta-\beta'|$ in our
definition, as in the proof of~\cite[Theorem 6.4]{PP}. Both endpoints
belong to $E_\alpha$, so taking the nearer one gives the same lower
limit. The hyperbolic fixed points are precisely the real quadratic
irrationals, and excluding the endpoints of the translates removes
$E_\alpha$. Thus to find $K_\alpha$ we may take the supremum over
quadratic irrationals alone.

Density does not imply that a given value is attained at a quadratic
irrational. In fact there is an arithmetic restriction on all such
values.

\begin{corollary}\label{field}
If $\xi$ is a real quadratic irrational outside $E_\alpha$ and
$c_\alpha(\xi)\in\Q(\alpha)$, then $c_\alpha(\xi)\in\Q$.
In particular, $L_\alpha$ is never attained at a quadratic irrational.
\end{corollary}

\begin{proof}
Choose $r$ and $z=\rho+k$ attaining the minimum in~\eqref{finite}
and write
\[
 u=\frac{2(r-z)(r'-z')}{(r-r')(z-z')},\qquad c_\alpha(\xi)=|u|.
\]
If $\Q(r)=\Q(z)$, simultaneous conjugation fixes $u$, so $u$ is
rational. Otherwise the automorphism of $\Q(r,z)$ fixing $z$ and
interchanging $r,r'$ sends $u$ to $2-u$, by direct subtraction.
If $|u|\in\Q(\alpha)=\Q(z)$, it must fix $u$, whence $u=1$.
In either case $|u|$ is rational.

Now choose $\sigma\in T_\alpha$ and $\varepsilon\in\{0,1\}$ giving
the minimum for $L_\alpha$ in Section~\ref{sec:values}. Then
\[
 L_\alpha=\frac{2|\sigma'+\varepsilon|}{\sigma-\sigma'}
 =\left|1-\frac{\sigma+\sigma'+2\varepsilon}{\sigma-\sigma'}\right|.
\]
The numerator of the fraction on the right is positive and rational,
and its denominator is irrational. Thus
$L_\alpha\in\Q(\alpha)\setminus\Q$.
\end{proof}

The conjugation calculation is a special case of the arithmetic
of cross-ratios. In the notation of Simon~\cite[Lemma~3.3]{S} we have
$u=2-2/\operatorname{bir}(r',r;z',z)$.
Every value of the spectrum in $\Q(\alpha)\setminus\Q$ is therefore
a limit point by density. For $L_\alpha$ we see this directly from
$c_\alpha(\ph_m)\to L_\alpha$. It is attained, for example, whenever
the partial quotients tend to infinity. Already for the golden ratio
we have $K_{\ph_1}=L_{\ph_1}$, so even the maximum need not be
attained at a quadratic irrational.

For the golden ratio this last fact also follows from the proof
in Pejkovi\'c~\cite[\S2.3, (8)]{P}. Let $m$ be the least digit in
the period of $\xi$. At a fixed occurrence of $m$ in each repetition,
the limiting values $x,y$ of $x_j,y_j$ satisfy $x\le m+1$ and
$1/y\ge m$. With $D_r=x$ and $d_r=1/y$, inequality~(8) of~\cite{P}
is strict for $k=0$ if $x\le\ph_1/(2-\ph_1)$ and for $k=1$ otherwise,
since $x<1/y+3$.

Over a power series field with finite constant field, Bugeaud~\cite[Theorem~1.3]{B2} showed that
every nonzero value is attained at a quadratic power series.

For the period $(1,4)$ the single number $\ph_2$ already gives
the maximum. To see why bounded periods can fail so badly in general,
we shall look at the finite strings of digits which occur in them.

For a quadratic irrational $\theta$ let $\mathcal L(\theta)$ consist
of the nonempty finite words occurring in its period repeated indefinitely,
read in either direction. In particular a word can extend across the
end of a period. This set is closed under reversal and passage to
nonempty consecutive subwords. For example, $(4,1,4)$ belongs to
$\mathcal L([\overline{1,4}])$, whereas $(4,4)$ does not.

Bugeaud~\cite[Lemma 4.1]{B} characterized $c_\theta(\xi)=0$ by the
occurrence in $\xi$ of arbitrarily long repetitions of the period
of $\theta$ or its reversal. The next assertion is closely related
to the estimates in his proof, in view of the symmetry in~\eqref{finite}.
We give a direct proof from that formula. Here $\theta$ stays fixed
while the period used for approximation varies with $N$.

\begin{lemma}\label{word}
Let $(\alpha_N)$ be a sequence of real quadratic irrationals and let
$\theta$ be a fixed real quadratic irrational with $\theta\notin E_{\alpha_N}$
for all sufficiently large $N$. Then $c_{\alpha_N}(\theta)\to0$ if
and only if each word in $\mathcal L(\theta)$ belongs to
$\mathcal L(\alpha_N)$ for all sufficiently large $N$.
\end{lemma}

\begin{proof}
Suppose $c_{\alpha_N}(\theta)\to0$ and some $W\in\mathcal L(\theta)$
is missing from $\mathcal L(\alpha_N)$ along a subsequence.
In~\eqref{finite} we may take the minimizing $r\in T_\theta$ and $k$
fixed on a further subsequence. For the corresponding
$\rho\in T_{\alpha_N}$ put $p=1/\rho$ and $q=-\rho'$. Then
\[
 c_{\alpha_N}(\theta)=
 \frac{2|1-(r-k)p|\,|r'-k+q|}{(r-r')(1+pq)}.
\]
Both $p$ and $q$ lie in $(0,1)$, even if
the first digit of $\rho$ is unbounded. Passing to a further
subsequence, let $(p,q)\to(s,t)$ in $[0,1]^2$. We have
$1-(r-k)s=0$ or $r'-k+t=0$, so at least one of $s,t$ is an
irrational in $E_\theta$. Indeed $s=1/(r-k)$ in the first case
and $t=k-r'$ in the second. Its continued fraction contains $W$ or its
reversal arbitrarily far out. But the digits after the initial zero
in both $p$ and $q$ come from the repeated period of $\alpha_N$ read
in one direction or the other. Since every fixed prefix of an irrational
limit eventually stabilizes, we have a contradiction.

Conversely, fix $M$ and a rotation $r$ of the period of $\theta$.
For all large $N$ some $\rho\in T_{\alpha_N}$ has the same first $M$
digits as $r$. Taking $k=0$ in~\eqref{finite} and using $|r'-\rho'|\le1$
gives $c_{\alpha_N}(\theta)\le2|1/r-1/\rho|\le2/M^2$.
Indeed the reciprocals share $M$ digits after the initial zero and
thus lie in an interval of length at most $1/q_M^2$, where the common
convergent has denominator $q_M\ge M$ by the usual recurrence.
Letting $M$ tend to infinity proves the converse.
\end{proof}

For quadratic power series, Parkkonen and Paulin~\cite[Proposition 4.9]{PP2}
constructed examples with arbitrarily small Hurwitz constants by
concatenating all words of a given length over a finite alphabet.
See also Bugeaud~\cite[proof of Theorem 1.4]{B2}. The
same construction suggests looking for all words of any fixed
length. This leads to the following criterion over the reals.

\begin{proposition}\label{allwords}
For any sequence of real quadratic irrationals $\alpha_N$ we have
$K_{\alpha_N}\to0$ if and only if every nonempty finite word of
positive integers belongs to $\mathcal L(\alpha_N)$ for all sufficiently
large $N$, with the threshold allowed to depend on the word.
\end{proposition}

\begin{proof}
Suppose $K_{\alpha_N}\to0$. For a fixed nonempty word $W$ put
$\theta=[\overline W]$. We have $K_\theta>0$ by~\eqref{finite}, on
choosing a quadratic irrational outside $E_\theta$. Since
$K_{\alpha_N}=K_\theta$ whenever $\theta\in E_{\alpha_N}$, we have
$\theta\notin E_{\alpha_N}$ eventually. Now
$c_{\alpha_N}(\theta)\to0$, so Lemma~\ref{word} gives
$W\in\mathcal L(\alpha_N)$ eventually.

Conversely, fix $M$. The $M^M$ words of length $M$ on $\{1,\ldots,M\}$
all belong to $\mathcal L(\alpha_N)$ for every sufficiently large $N$.
Fix such an $N$ and any $\xi\notin\Q\cup E_{\alpha_N}$.
If infinitely many digits of $\xi$ exceed $M$, consider the cuts
just before those digits. Choose $\rho\in T_{\alpha_N}$ starting
with $M$, which is possible since the word of $M$ copies of $M$
occurs. Otherwise all sufficiently late digits belong to
$\{1,\ldots,M\}$. At each sufficiently late cut we can then choose
$\rho\in T_{\alpha_N}$ with the same first $M$ digits as $x_j$.
In either case there are infinitely many cuts at which
\[
 R(x_j,y_j;\rho)\le 2\left|\frac1{x_j}-\frac1\rho\right|\le 2/M .
\]
Indeed $|y_j+\rho'|\le1$. In the first case both reciprocals lie in
$[0,1/M]$. In the second the interval estimate in the proof of
Lemma~\ref{word} applies. Thus $K_{\alpha_N}\le2/M$.
\end{proof}

For a nonempty family $\mathcal A$ of real quadratic irrationals put
$\mathcal L=\bigcup_{\theta\in\mathcal A}\mathcal L(\theta)$.
We now compare the supremum over $\mathcal A$ with the supremum over
all quadratic irrationals. A single word missing from $\mathcal L$
is enough for the first supremum to tend to zero while the second
stays bounded away from zero.

\begin{theorem}\label{families}
There is a sequence of real quadratic irrationals $\alpha_N$ with least
period lengths tending to infinity, $E_{\alpha_N}\cap\mathcal A=\varnothing$ and
\[
 \sup_{\xi\in\mathcal A} c_{\alpha_N}(\xi)\to0,\qquad
 \liminf_{N\to\infty}K_{\alpha_N}>0
\]
if and only if some nonempty finite word of positive integers is missing from
$\mathcal L$. In that case we can choose the sequence so that
each $\alpha_N$ is purely periodic with odd least period length and
$\liminf_N c_{\alpha_N}(\theta)>0$ for every fixed quadratic irrational
$\theta$ whose repeated period contains a word outside $\mathcal L$.
\end{theorem}

\begin{proof}
If $\mathcal L$ contains every word, even pointwise convergence to
zero on $\mathcal A$ implies, by Lemma~\ref{word}, that every fixed
word belongs to $\mathcal L(\alpha_N)$ eventually. By
Proposition~\ref{allwords} this forces $K_{\alpha_N}\to0$.

Conversely, fix a nonempty word $W\notin\mathcal L$. We shall arrange that each fixed block occurring in the repeated
period of some $\xi\in\mathcal A$ occurs in the period of $\alpha_N$
for all sufficiently large $N$.
We insert $W$ once to ensure that no member of $\mathcal A$
belongs to $E_{\alpha_N}$. By isolating this copy of $W$ we can keep the longer
word $WW$ out of the period, so that $[\overline W]$ will still give
a positive lower bound for $K_{\alpha_N}$.

Choose $N$ larger than the length of $W$ and than every digit in
$W$. Concatenate all words in $\mathcal L$ of length $N$ on
$\{1,\ldots,N\}$ and one copy of $W$, separating consecutive blocks
cyclically by the digit $N+1$. For large $N$ there is at least one
block of length $N$ since the digits in the period of any one
fixed member of $\mathcal A$ are bounded.
If the resulting word has even length, replace one occurrence of
$N+1$ by two consecutive copies. Take $\alpha_N$ to be the purely
periodic continued fraction obtained by repeating the resulting word.
In the modified word there is a unique adjacent pair of separators,
and in the unmodified word there is a unique shorter block between
separators. Thus in either case the word is primitive. Its length
is odd and tends to infinity. Doubling a separator does not change
which words occur without a separator.

The occurrence of $W$ excludes every member of $\mathcal A$ from
$E_{\alpha_N}$. To see that $c_{\alpha_N}(\xi)\le2/N$ uniformly
for $\xi\in\mathcal A$, use the two cases in the proof of
Proposition~\ref{allwords}. If the period of $\xi$ contains a digit
greater than $N$, take cuts just before that digit and use a rotation
of the new period starting with the separator $N+1$. Otherwise every
block of length $N$ in the periodic tail of $\xi$ occurs in the new
period, so we can match all $N$ digits.

For a fixed $\theta$ as in the statement, extend a missing block of
its repeated period to length greater than $|W|$. The resulting block
is still missing since $\mathcal L$ is closed under taking subwords. For large $N$ this
block cannot contain $N+1$, cannot fit in $W$ or its reversal, and
cannot occur inside any of the other blocks. Since the least
period lengths of $\alpha_N$ tend to infinity, $\theta$ lies outside
$E_{\alpha_N}$ for all large $N$. If the lower limit of
$c_{\alpha_N}(\theta)$ were zero, we could choose a subsequence along
which these constants tend to zero. Lemma~\ref{word} would then force
this very block to occur.
Thus $\liminf_N c_{\alpha_N}(\theta)>0$. Taking $\theta=[\overline W]$ gives the assertion about
$K_{\alpha_N}$.
\end{proof}

As an application let $\mathcal A$ consist of all real quadratic
irrationals of least period length at most a fixed integer $\ell\ge1$.
For example, the word consisting of $\ell$ ones followed by a $2$ is
missing. If it occurred in a sequence of period $d\le \ell$, the final
$2$ would have to agree with the $1$ lying $d$ places before it.

In fact every periodic sequence of least period length greater than
$\ell$ contains a block outside $\mathcal L$. Otherwise some $d\le \ell$
would be a period of arbitrarily long initial segments, and hence
of the entire sequence. Thus $c_{\alpha_N}(\xi)$ tends to zero
uniformly for periods of length at most $\ell$, whereas for every fixed
quadratic irrational of greater least period length the corresponding
constants stay bounded away from zero.

In particular, take $\ell=1$. Since every $\ph_m$ then belongs to
$\mathcal A$ and the limit defining $L_{\alpha_N}$ exists for each
fixed $N$ by Section~\ref{sec:values}, we obtain
\[
 0\le
 \frac{\max\{c_{\alpha_N}(\ph_1),L_{\alpha_N}\}}{K_{\alpha_N}}
 \le\frac{\sup_{m\ge1}c_{\alpha_N}(\ph_m)}{K_{\alpha_N}}
 \longrightarrow0 .
\]
Thus the value predicted by Bugeaud's formula~\eqref{prediction}
can be an arbitrarily small fraction of the Hurwitz constant.

This conclusion holds for either convention on the orbit. Indeed,
the product of the matrices
$\left(\begin{smallmatrix}a&1\\1&0\end{smallmatrix}\right)$
taken in order over the shortest period of $\alpha_N$ fixes both
$\alpha_N$ and
$\alpha_N'$ and has determinant $-1$ since the period length is odd.
Composing on the right with this transformation changes the sign of
the determinant without changing the images of the two endpoints.
Hence the two unions of orbits agree for every $\alpha_N$ in this
construction.

\end{document}